\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\newcommand{\kk}{\mathbb K}
\newcommand{\Rk}{\widetilde{\mathrm R}}
\newcommand{\rk}{\mathrm R}
\newcommand{\ER}{\exists\mathbb R}
\newcommand{\coER}{\mathrm{co}\text{-}\exists\mathbb R}
\title{A Finite Test for Universal Inequalities\\ of Asymptotic Tensor Rank}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={A Finite Test for Universal Inequalities of Asymptotic Tensor Rank},pdfdisplaydoctitle=true}
\begin{document}
\maketitle
\begin{abstract}
We characterize universal weighted sum inequalities for the asymptotic
ranks of homogeneous tensor polynomials of a common degree, formed by
direct sums and grouped tensor products. With $a$ terms on the left,
it suffices to test scalar polynomials on $a$ nonnegative rows,
taking a separate maximum for each polynomial. This row bound is
sharp. The answer is independent of the field. For rational data
the decision problem is $\coER$-complete already for two quadratic
terms on the left, whereas linear polynomials admit a linear program.
For certain false quadratic comparisons with $O(n)$ monomial
occurrences, every tensor counterexample requires a dimension
greater than $2^{2^{n-1}}$. Every failure has symmetric zero-one witnesses of equal side and full
flattening ranks. In characteristic zero one may instead use smooth
rational cubic hypersurfaces with independently prescribed minimum
Hessian rank schemes. We also describe limiting mixed-power ranks
and realize compact sets star-shaped about zero as limits of rescaled
joint spectral images. The proof uses Strassen's spectral duality
and the rectangular rank theorem and separated tensors of Alman,
Conner, Micha{\l}ek and Vassilevska Williams.
\end{abstract}

\medskip
\begin{center}
\begin{minipage}{.91\linewidth}
\color{ink}
\textbf{The finite test.} Interpret $+$ as direct sum and products
as grouped tensor products inside $\Rk$. The two universal statements
below are equivalent for nonnegative weights and polynomials with
nonnegative integer coefficients of one common positive degree.
\begin{align*}
 &\sum_{i=1}^a u_i\Rk(P_i(T))\le\sum_{j=1}^b v_j\Rk(Q_j(T))
 &&\text{for all tensor tuples }T,\\[3pt]
 &\sum_{i=1}^a u_i\max_{s\le a}P_i(x_s)\le
   \sum_{j=1}^b v_j\max_{s\le a}Q_j(x_s)
 &&\text{for all }x_s\in\mathbb R_{\ge0}^m.
\end{align*}
\end{minipage}
\end{center}
\newpage
\tableofcontents

\section{Introduction}
\label{sec:intro}

How large can the sum of the costs of three pairwise products be,
relative to the cost of squaring their direct sum? Even for three
inputs this question exposes a distinction between optimizing one
cost and optimizing several costs at once.

Write $\Rk(A)$ for the asymptotic rank of a three-tensor $A$,
the limiting $q$th root of the ordinary tensor rank of its $q$th
grouped power. Write $\oplus$ for direct sum and $\boxtimes$ for
the tensor product with corresponding factors grouped together.
Take three tensors $A_1,A_2,A_3$ over a common field, at least one
nonzero, and set $S=A_1\oplus A_2\oplus A_3$. We will show that
over every field
\begin{equation}\label{eq:intro-two}
 \sup\frac{\sum_{i<j}\Rk(A_i\oplus A_j)}{\Rk(S)}=3,
 \qquad
 \sup\frac{\sum_{i<j}\Rk(A_i\boxtimes A_j)}{\Rk(S)^2}
 =\frac34 .
\end{equation}
The suprema run over all formats. On diagonal tensors of sizes
$x_1,x_2,x_3$ these expressions become
\[
 2\quad\text{and}\quad
 \frac{x_1x_2+x_1x_3+x_2x_3}{(x_1+x_2+x_3)^2}\le\frac13.
\]
The second sharp constant for general tensors is more than twice
the diagonal answer. Yet we can obtain it by optimizing ordinary
quadratics on precisely the same triangle used in the diagonal
calculation.

\subsection{Three different maximizers}

Strassen's spectral duality \cite{Strassen} expresses asymptotic
rank as a maximum over functions $F$ that respect direct sums,
grouped products and restriction. For a fixed triple, every such
function gives a nonnegative row
\[
 \frac{1}{\Rk(S)}\big(F(A_1),F(A_2),F(A_3)\big)
\]
whose entries sum to at most one. The normalized cost of each
pairwise product is the maximum of $x_i x_j$ on the set of these
rows. It is at most $1/4$. Each pairwise sum costs at most one by
the same argument. This gives both upper bounds in
\eqref{eq:intro-two}.

To see what equality would require for the products, consider the
simplex $x_1+x_2+x_3=1$ in the nonnegative orthant. The three
products reach their individual maxima at the three different
edge midpoints. The sum of the products reaches its maximum at
the barycenter. This distinction is visible in
Figure~\ref{fig:intro-simplex}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (A) at (0,0);
\coordinate (B) at (5,0);
\coordinate (C) at (2.5,4.33013);
\coordinate (D) at (2.5,0);
\coordinate (E) at (3.75,2.16506);
\coordinate (F) at (1.25,2.16506);
\coordinate (G) at (2.5,1.44338);
\fill[blue!4] (A)--(B)--(C)--cycle;
\draw[black!75,thick] (A)--(B)--(C)--cycle;
\draw[black!35,dashed] (A)--(E) (B)--(F) (C)--(D);
\draw[blue!60!black,thick] (D)--(E)--(F)--cycle;
\foreach \p in {A,B,C} {\fill (\p) circle (1.7pt);}
\foreach \p in {D,E,F} {\fill[blue!60!black] (\p) circle (2.6pt);}
\fill[red!65!black] (G) circle (2.6pt);
\node[below left] at (A) {$e_1$};
\node[below right] at (B) {$e_2$};
\node[above] at (C) {$e_3$};
\node[below=3pt] at (D) {$x_1x_2=\tfrac14$};
\node[left=4pt] at (F) {$x_1x_3=\tfrac14$};
\node[right=4pt] at (E) {$x_2x_3=\tfrac14$};
\node[fill=blue!4,inner sep=1pt,above=4pt,text=red!65!black]
 at (G) {$\tfrac13$};
\end{tikzpicture}
\caption{At the center the sum of the three products equals $1/3$.
At each marked midpoint one product equals $1/4$. Maximizing
each product on the same three-point set and adding the answers
gives $3/4$.}
\label{fig:intro-simplex}
\end{figure}

In fact the most one can obtain with two rows is $1/2$.
Assign each pair to a row maximizing its product, breaking ties
arbitrarily. Some row receives at least two pairs. Their contribution
has the form $x_i(x_j+x_k)\le1/4$, and the remaining product adds
at most $1/4$. Two distinct midpoints attain the bound. Thus the
successive answers with one, two and three rows are
\[
                  \frac13,\qquad\frac12,\qquad\frac34 .
\]
The same three midpoints make the maximum of every pairwise sum
equal to one. To conclude \eqref{eq:intro-two}, it suffices to
construct triples that approximate these three rows and have no
other row giving a larger normalization. The finite realization
theorem below does exactly this. In particular a single sequence
of triples approaches both suprema at once.

\subsection{The universal question}

A polynomial with nonnegative integral coefficients can be evaluated
on tensors by using direct sums, grouped products and repeated
copies. For instance $2X_1X_2+X_3^2$ gives the direct sum of two
copies of $A_1\boxtimes A_2$ and one of $A_3\boxtimes A_3$.
The questions in \eqref{eq:intro-two} fit this language since
$\Rk(S)^2=\Rk(S\boxtimes S)$. Real weights outside the rank
allow us to ask for sharp constants without interpreting nonintegral
multiplicities of a tensor.

\medskip
\noindent\textbf{Finite test (Theorem~\ref{thm:scalar}).}
Let $P_1,\ldots,P_a,Q_1,\ldots,Q_b$ be polynomials of the above
kind in $m$ variables, homogeneous of the same positive degree.
Let $u_i,v_j$ be nonnegative real weights. Over any fixed field
$\kk$, the inequality
\[
 \sum_{i=1}^a u_i\Rk(P_i(T))\le
 \sum_{j=1}^b v_j\Rk(Q_j(T))
\]
holds for every $m$-tuple of three-tensors of arbitrary dimensions
if and only if
\[
 \sum_{i=1}^a u_i\max_{1\le s\le a}P_i(x_s)\le
 \sum_{j=1}^b v_j\max_{1\le s\le a}Q_j(x_s)
 \qquad\text{for all }x_1,\ldots,x_a\in\mathbb R_{\ge0}^m .
\]
\medskip

Finiteness concerns the number of real variables and polynomial
conditions. The entries of the rows vary continuously. There is no
prescribed list of tensor dimensions to check. The equivalence
eliminates the field, and the number of rows depends only on the
number of left terms. Even with just one right term the preceding
triangle shows why reducing the row count can change the answer.
With a single left term the test is ordinary polynomial comparison
on the orthant.

One implication follows immediately from duality. For a given tensor
tuple choose a maximizing spectral point for each left term. Recording
their values on the inputs preserves the left side exactly, while
the right side can only decrease. The substantive direction goes
from a failure on arbitrary scalar rows to a failure on actual
tensors over the specified field. A finite set of points in an
orthant has no a priori reason to be part of the spectral image of
one tensor tuple. We need to control all other points of that image
as well.

\subsection{From a rectangular rank theorem to arbitrary rows}

Our input for this direction is the sharp rectangular asymptotic
rank theorem of Alman, Conner, Micha{\l}ek and Vassilevska Williams
\cite[Theorem~1.2]{BRect}. Their proof of
\cite[Corollary~8.1]{BRect} already gives a way of choosing tensors
of large individual rank whose mixed products are much less costly
than the product of the two ranks. It also supplies the passage to
symmetric binary arrays using rectangular formats and the universal
power construction of Kaski and Micha{\l}ek \cite{BKM}. We rely
on the rectangular theorem as an external result. Section~\ref{sec:blocks}
gives the separation argument with estimates for the number of
blocks, common dimensions and full flattening ranks.

Here is the step that turns separation into a universal test. Choose
one block $B_s$ per desired row and put $r_s=\Rk(B_s)$. At any
spectral point the numbers $y_s=F(B_s)/r_s$ belong to $[0,1]$ and
\[
 y_sy_t\le
 \frac{\Rk(B_s\boxtimes B_t)}{r_sr_t}=o(1)
 \qquad(s\ne t).
\]
At most one of them can stay large. Conversely each can reach one
while all the others vanish in the limit. Now build the $i$th
input using approximately $Lx_{si}/r_s$ copies of block $s$,
for a common large scale $L$. Its normalized evaluation is close
to $\sum_s y_s x_{si}$. The same coefficients $y_s$ occur in
every column. Up to small errors, every evaluation row lies below
one of the target rows coordinatewise, and every target row is
approached. Theorem~\ref{thm:rows} makes this argument uniform.
Homogeneity then cancels the common scale from the comparison.
The multiplicities involve the individual asymptotic ranks. The
decision procedure for the inequality itself requires no access to
these numbers.

\subsection{What the test decides and what it realizes}

\paragraph{Algorithms.}
For real algebraic weights the scalar criterion is decidable by
quantifier elimination. With rational input data the degree-one
case admits a linear programming test. Already for quadratics,
validity with one left term is $\mathrm{coNP}$-complete, and
validity with two left terms is complete for the complement of the
existential theory of the reals. Thus the number of independently
maximized terms affects both the optimal constants and the complexity
of certifying them. These statements concern universal validity.
They give no procedure for computing the asymptotic rank of an
individual tensor. The distinction has quantitative force.
Theorem~\ref{thm:huge} constructs false comparisons with two
quadratic terms on the left and $O(n)$ monomial occurrences for
which every tensor counterexample needs a dimension greater than
$2^{2^{n-1}}$.

\paragraph{Joint values.}
The construction also controls limits of normalized ranks of mixed
powers. A compact set of nonnegative rows describes the joint
limits by taking monomial maxima, including for infinitely many
exponents. To go further and realize the actual segments between
the origin and the rows, we use the additional input of
path-connectedness of the spectrum \cite{BVZ,BZhou}.
Theorems~\ref{thm:segmentsblocks} and \ref{thm:compactstars} then
give a realization of every nonempty compact subset of the orthant
star-shaped about zero as a Hausdorff limit of joint spectral
images divided by a common scale. Indeed one takes successively
finer finite nets in the set and joins each net point to zero.
All segments stay inside the set, while their union contains the
net. This conclusion reaches continuous objectives that need not
be monotone. The finite test itself uses no connectedness theorem.

\paragraph{Restrictions on the witnesses.}
A false inequality has witnesses among symmetric zero-one arrays
of a common side $N$, with full flattening ranks and individual
asymptotic ranks $N^{2/\sqrt3+o(1)}$ along a sequence. A separate
result in characteristic zero allows one to prescribe a different
nonempty projective scheme for each input. The input may be the
polarization of a smooth rational cubic with that minimum Hessian
rank scheme, or the multiplication tensor of a graded Gorenstein
algebra with the given Jordan scheme. The key estimate
in Theorem~\ref{thm:g-complete} is a linear bound on the ordinary
rank of a correction imposing the geometry. At the scales of
interest that correction is negligible for every spectral point.
Theorem~\ref{thm:g-test} transfers the scalar test and the mixed
profiles to these families.

\section{Spectral evaluation and earlier results}\label{sec:background}
\subsection{Conventions and a perturbation bound}
For $T\in V_1\otimes V_2\otimes V_3$ over $\kk$ let $\rk(T)$
be the least number of pure tensors summing to $T$. All vector
spaces are finite dimensional. The three positions are ordered.
A restriction is the image under a tensor product of three linear
maps. A zero extension of a tensor and the original tensor restrict
to each other. Thus one may add unused dimensions at any time.
A flattening regards one factor as the dual of the source of a
linear map with target the product of the other two factors.
We call $T$ concise if each flattening is injective on that dual
space. When all dimensions equal $N$ we call $N$ the side. A binary
array has entries in $\{0,1\}$, also when the field is larger.
Symmetry will never restrict which pure tensors are allowed in a
rank decomposition.

Write $\langle n\rangle=\sum_{i=1}^n e_i\otimes e_i\otimes e_i$.
It has rank $n$ by flattening, and $T$ is a restriction of
$\langle n\rangle$ exactly when $\rk(T)\le n$. The direct sum
$S\oplus T$ has just two designated blocks, one on each of the
original triples of spaces, and is zero elsewhere. The grouped
product $S\boxtimes T$ takes the tensor product in each of the
three positions. It is commutative and associative up to changes
of bases. These operations distribute, and
$\langle n\rangle\boxtimes T$ is equivalent to $n$ direct copies
of $T$. We take the zeroth power to be $\langle1\rangle$.
For $T\ne0$ the limit
\[
 \Rk(T)=\lim_{q\to\infty}\rk(T^{\boxtimes q})^{1/q}
       =\inf_{q\ge1}\rk(T^{\boxtimes q})^{1/q}
\]
exists by subadditivity of the logarithm of the sequence of ranks.
Put $\Rk(0)=0$. Restriction monotonicity and submultiplicativity
follow by taking powers. Taking a subsequence proves
$\Rk(T^{\boxtimes q})=\Rk(T)^q$ for positive integers $q$.

Let $\Delta$ be the asymptotic spectrum of three-tensors over the
fixed field. Its elements are nonnegative real-valued functions $F$
monotone under restriction, with
\[
 F(\langle n\rangle)=n,\qquad
 F(S\oplus T)=F(S)+F(T),\qquad
 F(S\boxtimes T)=F(S)F(T).
\]
Each flattening rank is such a function. For $T\ne0$ one can
contract against three covectors to obtain the scalar one, so
$1\le F(T)\le\rk(T)$. The space of all functions satisfying these
closed conditions is a closed subset of the compact product
of the intervals $[0,\rk(T)]$, taking standard coordinate spaces
as representatives. This also describes its topology. The bound
on the powers improves the upper endpoint to $\Rk(T)$.
The substantive converse is the following external theorem.
\begin{theorem}[Strassen {\cite{Strassen,WZ}}]\label{thm:dual}
For every three-tensor over the fixed field,
$\Rk(T)=\max_{F\in\Delta}F(T)$.
\end{theorem}
In using the abstract form of the theorem one orders tensors
by restriction and takes mutual restriction classes. The natural
numbers embed with their usual order by the diagonal calculation.
Addition and multiplication preserve the order. For any $S$ and
nonzero $T$, $S$ is a restriction of $\rk(S)$ copies of $T$.
These are the comparison hypotheses of the spectral theorem.
No algebraic closure or generic choice of a spectral point is involved.

\begin{lemma}\label{lem:pert}
For tensors $S,T$ in one format and all $F\in\Delta$,
\[
 |F(S)-F(T)|\le F(S-T)\le\rk(S-T).
\]
The same bound by ordinary rank holds for
$|\Rk(S)-\Rk(T)|$.
\end{lemma}
\begin{proof}
The sum of two tensors in one format is a restriction of their
direct sum by adding the two copies in each leg. Apply this to
$S=T+(S-T)$ and interchange $S,T$. Multiplication by a nonzero
scalar is an invertible change in one leg. Finally take maxima.
\end{proof}

A useful consequence is uniform stability of polynomial expressions.
If $F(T_i)/L$ and $F(S_i)/L$ lie in $[0,M]$ for all $F$, with
$L,M>0$, and the rank costs of the changes are at most $\epsilon L$,
then for a homogeneous polynomial $P$ of degree $d\ge1$ with
nonnegative integer coefficients,
\[
 \frac{|\Rk(P(T))-\Rk(P(S))|}{L^d}
 \le d M^{d-1} P(1,\ldots,1)\epsilon .
\]
Indeed a telescoping expansion changes one factor at a time, and
the bound holds before taking either maximum. The estimate allows
the maximizing points to move arbitrarily under the perturbation.

\subsection{Related questions}
Strassen's work on the exponent of matrix multiplication and
degeneration \cite{S86,Strassen,S91} is the source of the spectral
viewpoint. The survey of Wigderson and Zuiddam \cite{WZ}
develops its general semiring form. The explicit construction of
points is a separate line of research. Christandl, Vrana and
Zuiddam \cite{CVZ} construct quantum functionals over the complex
numbers. Alman, Li and Pratt \cite{ALP} analyze the edge of the
spectrum over arbitrary fields. Our finite rows need not themselves
be the evaluations of any fixed tensor tuple. We do not need a
parametrization of the spectrum.

The topology matters when studying the whole evaluation image.
Vrana and Zuiddam \cite{BVZ} prove path-connectedness for complex
tensors. Zhou \cite[Corollary 4.8]{BZhou} proves it over arbitrary
fields and studies spectral geometry by moving tensor legs.
We use the resulting intermediate value property to recover all
points along specified segments. By contrast, the inequality test
only uses extrema and does not require connectedness.

The question of a universal exponent asks for the largest
asymptotic rank in a given format. Relevant milestones include
the universal sequence construction \cite{BKM}, the bounds of
Alman, Micha{\l}ek and Vassilevska Williams \cite{AMW}, and the
sharp formula of \cite{BRect}. The distinction between an upper
bound for every tensor in a format and a lower bound for a
suitable sequence of tensors is essential for this paper. We
apply the upper bound to products of \emph{different} blocks and
the lower bound to each block separately. Individual tensor
upper bounds, as in the speedup results of Alman and Li \cite{AL},
answer a different question.

Christandl, Hoeberechts, Nieuwboer, Vrana and Zuiddam \cite{CHNVZ}
study polynomial equations for asymptotic rank sublevel sets in
fixed format. Our polynomials have tensors as letters and take
values in varying formats. Their coefficients are multiplicities.
In particular, allowing negative coefficients by moving a monomial
across a rank sign is generally invalid. The classical example
of nonadditivity for ordinary rank due to Shitov \cite{Shitov}
also concerns a different invariant. Ordinary rank need not
agree with the maximum over the asymptotic spectrum.

\subsection{A sufficient condition for other semirings}
For clarity, the following isolates the part of the
finite test that comes from small products. Consider any commutative
semiring $S$ with a nonempty compact space of unital homomorphisms
$\phi:S\to\mathbb R_{\ge0}$ in the pointwise topology.
Set $r(X)=\max_\phi\phi(X)$. Suppose that for each
$p\ge2$ there are $p$ elements of positive value, varying along a
sequence, for which
\begin{equation}\label{eq:abstract}
 \max_{i\ne j}\frac{r(B_iB_j)}{r(B_i)r(B_j)}\longrightarrow0 .
\end{equation}
\begin{proposition}\label{prop:abstract}
For this semiring the universal comparisons of Theorem~\ref{thm:scalar}
for $r$ are exactly the scalar comparisons of that theorem.
\end{proposition}
\begin{proof}
Keeping one maximizer for each left term proves one implication.
For the other, let $x_s$ be finitely many rows, repeated if
necessary to have at least two. At each stage choose $L$ such
that $\max_s r(B_s)/L\to0$. Put
$C_i=\sum_s\lfloor Lx_{si}/r(B_s)\rfloor B_s$ in the semiring.
The vector $\phi(C)/L$ differs uniformly by $o(1)$ from
$\sum_s h_s x_s$, where $h_s=\phi(B_s)/r(B_s)$. If $\eta$
bounds the displayed product ratios then at most one $h_s$
exceeds $\sqrt\eta$. Hence the latter sum lies within
$\sqrt\eta\sum_s\|x_s\|_\infty$ of some segment $[0,x_s]$.
Each endpoint $x_s$ is approximated by taking a maximizer of $B_s$.
Monotonicity and continuity of every polynomial imply convergence
of its maximum to the largest row value after division by $L^d$.
A strict failure transfers.
\end{proof}

In fact \eqref{eq:abstract} is necessary if all comparisons,
including those with arbitrarily many variables, obey the scalar
test. The following argument is useful because the simpler
condition of near-maximal failure of direct-sum additivity alone
does not immediately control mixed products.

\begin{proposition}[A diagnostic family]\label{prop:diagnostic}
For a fixed $p\ge2$ it suffices for \eqref{eq:abstract} at that
$p$ that, for all $0<\epsilon<1$, some tuple $B$ satisfies
\[
 \sum_{i=1}^p r(B_i^2)>
 (p-\epsilon)r\big((\textstyle\sum_i B_i)^2\big)
       +\sum_{i<j}r(B_i B_j).
\]
In particular the full comparison principle is equivalent to
\eqref{eq:abstract} for every $p$.
\end{proposition}
\begin{proof}
Write $M=r(\sum_i B_i)$. It must be positive, since
$r(B_i)\le M$ and $r(B_i^2)=r(B_i)^2$. Subtract the left
sum from $pM^2$. We obtain
\[
 \sum_i(M^2-r(B_i)^2)+\sum_{i<j}r(B_i B_j)<\epsilon M^2 .
\]
All summands are nonnegative. Each $r(B_i)$ therefore exceeds
$\sqrt{1-\epsilon}\,M$, and every mixed ratio is below
$\epsilon/(1-\epsilon)$. To deduce the last assertion, on the
$p$ unit rows the displayed strict comparison in the statement
holds with values $p$ and $p-\epsilon$. Apply the comparison
principle to the failure of the reverse weak inequality and
then use Proposition~\ref{prop:abstract}.
\end{proof}

Thus quadratic comparisons already detect whether the full test
is available in a given semiring. They do not need to measure
dimensions, individual spectral points or rates of convergence.
For tensor applications we will need each of these estimates in
addition to the qualitative principle.

\section{Rectangular formats and simultaneous separation}
\label{sec:blocks}

A large asymptotic rank by itself gives no control over the points
of the spectrum where this rank is attained. The useful quantity for
two tensors is the cost of their grouped product relative to the
product of their separate costs. To see why, write
\[
 h_A(F)=\frac{F(A)}{\Rk(A)},\qquad
 h_B(F)=\frac{F(B)}{\Rk(B)}
\]
for nonzero $A,B$. These functions take values in $[0,1]$ and each
attains one. Spectral duality gives
\begin{equation}\label{eq:crossheight}
 \max_F h_A(F)h_B(F)=
 \frac{\Rk(A\boxtimes B)}{\Rk(A)\Rk(B)}.
\end{equation}
If the fraction is small, each point where one function is large is
a point where the other is small. In particular this reasoning controls
\emph{every} maximizer, even when the maximizer is far from unique.

The direct-sum construction of Alman, Conner, Micha{\l}ek and
Vassilevska Williams \cite[proof of Corollary~8.1]{BRect} supplies
precisely this phenomenon. Their proof already contains the strict
saving on mixed products, the use of histogram tensors in unequal
formats and the passage to symmetric zero-one arrays. We develop these
ingredients with a common prescribed size, a bound on the dependence
on the number of arrays and an explicit treatment of the cost of full
local ranks. The field is fixed when taking a limit. The same arrays
will work in each field, although the normalizing ranks in
\eqref{eq:crossheight} may depend on it.

\begin{theorem}[Separated arrays]\label{thm:blocks}
Put $\rho=\sqrt{3}/2$. Fix an integer $p\ge1$ and a real
$\rho<\beta<1$. For every sufficiently large integer $n$ there are
$p$ symmetric zero-one arrays $B_1,\ldots,B_p$ of common side
$N=\lceil n^\beta\rceil$ with the following properties.
\begin{enumerate}
\item Over every field each array has all three local ranks equal to $N$.
In the displayed coordinate system each admits a slice equal to $I_N$.
\item For every fixed field, simultaneously for $1\le s\le p$,
\[
 n^{1-o(1)}\le \Rk(B_s)\le 6n+3N.
\]
\item There is a constant $c_\beta>0$, independent of $p$, such that for
$s\ne t$ over every field,
\[
 \Rk(B_s\boxtimes B_t)\le 36 n^{2-c_\beta/p}+36Nn+9N^2 .
\]
\end{enumerate}
Consequently the mixed ranks are $O(n^{2-\delta})$ with
$\delta=\min\{c_\beta/p,1-\beta\}>0$, and the fractions in
\eqref{eq:crossheight} are at most $n^{-\delta+o(1)}$.
\end{theorem}

The exponent of each array in terms of its actual side is
$1/\beta+o(1)$. One first fixes $\beta$ close to $\rho$, then takes
$n$ large. Shrinking the available interval for $\beta$ costs
separation. We quantify this tradeoff below.

\subsection{The exact external input}

For $a=(a_1,a_2,a_3)$ a triple of positive real numbers, let
$\mathcal T_n(a)$ consist of tensors whose $i$th dimension is at most
$\lfloor n^{a_i}\rfloor$. Zero extension and projection allow us to
use the largest permitted dimensions in taking a supremum.
We need only the following part of the rectangular theorem of
\cite[Theorem~1.2]{BRect}. If $a$ is the side triple of an acute
triangle of area $\mathcal A(a)$, put
\[
 D(a)=\frac{a_1a_2a_3}{2\mathcal A(a)}.
\]
For every field $\kk$ one has
\begin{align}
 \Rk(T)&\le n^{D(a)}
 &&(T\in\mathcal T_n(a),\ n\ge2),\label{eq:brectup}\\
 \lim_{n\to\infty}\sup_{0\ne T\in\mathcal T_n(a)}
       \log_n\Rk(T)&=D(a).
 \label{eq:brectlo}
\end{align}
Here and below bases $n$ are integers. In particular, the upper bound
is at the chosen scale, whereas sharpness is a limiting assertion.
The distinction allows us to give numerical upper bounds on all
mixed products without any estimate on how soon near-extremal
individual ranks occur. Both assertions are used as external
theorems. None of the subsequent arguments requires the proof of the
rectangular bound or any assertion about extremizers at equality.

By the sine rule $D(a)$ is the circumdiameter. It is homogeneous of
degree one. The acute region is open, and a sufficiently small box
centered at $(\rho,\rho,\rho)$ lies in this region. All triples we
use, including midpoints after arbitrary permutations, will be in
that box. Thus \eqref{eq:brectup} on acute triples suffices even for
the mixed products, by homogeneity. Nothing will depend on how one
continues the diameter formula to triples violating a triangle
inequality.

Here is the basic mechanism. Suppose that $D(a)=D(b)=1$ and that
$\Rk(A),\Rk(B)$ are both $n^{1+o(1)}$ in the two respective formats.
If $D(a+b)\le 2-\eta$ with $\eta>0$, the grouped format lies in
$\mathcal T_n(a+b)$, so
\[
 \frac{\Rk(A\boxtimes B)}{\Rk(A)\Rk(B)}
 \le n^{-\eta+o(1)}.
\]
This estimate uses the \emph{individual} rectangular dimensions.
Replacing them prematurely by a common side destroys the information
which distinguishes $a$ from $b$. We retain the three dimensions
until after expanding each symmetrized product.

\subsection{A quadratic estimate for the loss of diameter}

Let $v$ be an acute side triple. If $p_1,p_2,p_3$ are nonnegative
numbers of sum one, set
\[
 Q_p(v)=4(p_2p_3v_1^2+p_3p_1v_2^2+p_1p_2v_3^2).
\]
For fixed $p$ this is a quadratic form on all of $\mathbb R^3$,
including vectors of signed differences. The following argument gives
a quantitative replacement for strict convexity of the arcsine
used in \cite[\S 8.1]{BRect}.

\begin{lemma}\label{lem:varianceblocks}
For an acute side triple $v$,
\[
 D(v)^2=\max_{p_i\ge0,\ \sum_i p_i=1} Q_p(v).
\]
The unique maximizing weights are the barycentric coordinates of
the circumcenter. On a closed box of sufficiently small fixed radius
around $(\rho,\rho,\rho)$, these coordinates are all at least $1/4$.
\end{lemma}

\begin{proof}
Place the vertices $u_1,u_2,u_3$ in the Euclidean plane with
$u_i$ opposite the side of length $v_i$. Translate the circumcenter
to zero. Each $\|u_i\|$ equals $D(v)/2$. Expanding the squares gives
\[
 \frac14 Q_p(v)
 =\sum_{i<j}p_i p_j\|u_i-u_j\|^2
 =\frac{D(v)^2}4-\left\|\sum_i p_i u_i\right\|^2.
\]
Acuteness puts the center strictly inside the triangle. The last
term therefore vanishes at a probability vector with positive
coordinates, unique by affine independence. Near an equilateral
triangle one may place two vertices on the horizontal axis and
choose the third above it, continuously in $v$. The circumcenter
is the solution of two independent linear equations obtained by
subtracting squared distances. Its barycentric coordinates are
continuous as well and equal $1/3$ at the equilateral triple.
\end{proof}

Fix such a closed box $K$, invariant under permutations, contained
in $(0,1)^3$ and in the acute region. Write $|\,\cdot\,|$ for
Euclidean norm in the space of triples.

\begin{lemma}[Two-sided curvature estimate]\label{lem:bcurvature}
There is a finite constant $C$ depending only on $K$ such that if
$a,b\in K$ and $D(a)=D(b)=1$, then
\[
 \frac1{16}|a-b|^2\ \le\ 2-D(a+b)\ \le\ C |a-b|^2 .
\]
\end{lemma}
\begin{proof}
Write $w=(a+b)/2$ and choose the maximizing $p$ for $w$. Then
\[
 D(w)^2=\frac{Q_p(a)+Q_p(b)}2-\frac14 Q_p(a-b)
 \le 1-\frac1{16}|a-b|^2.
\]
Indeed $4p_jp_k\ge 1/4$ in each term. Since $0\le D(w)\le1$,
$2(1-D(w))\ge1-D(w)^2$, proving the first estimate.
For the other direction the function $D$ is smooth near $K$ by
Heron's formula and positivity of the area. If $H$ bounds the
operator norm of its Hessian on $K$, Taylor's formula along the two
segments from $w$ to $a,b$ gives
\[
 |D(a)+D(b)-2D(w)|\le \tfrac14 H |a-b|^2.
\]
The linear terms cancel. The result follows with $C=H/4$.
\end{proof}

\subsection{Packing the unit surface modulo permutations}

There are two independent shape parameters available. Using both
changes the order of the saving as a function of the number of
tensors. For $a,b\in K$ with $D(a)=D(b)=1$, put
\[
 g(a,b)=\min_{\pi,\tau\in S_3}\bigl(2-D(\pi a+\tau b)\bigr).
\]
This is the saving guaranteed by the rectangular formula for the
least favorable pair of orientations. A gap for a single orientation
would be insufficient for symmetric arrays.

\begin{proposition}\label{prop:packingblocks}
For $\rho<\beta<1$ and $p\ge2$, one can choose $p$ triples
$a^{(s)}\in K$ of diameter one, with all entries strictly less
than $\beta$, satisfying
\[
 \min_{s\ne t}g(a^{(s)},a^{(t)})
 \ \ge\ c_0\frac{(\beta-\rho)^2}{p}
\]
for an absolute $c_0>0$ once $K$ has been fixed. Conversely any $p$
such triples have some distinct indices with
\[
 g(a^{(s)},a^{(t)})\le C_0\frac{(\beta-\rho)^2}{p}
\]
for a constant $C_0$ depending only on $K$.
\end{proposition}

\begin{proof}
Put $u=\beta-\rho$. Choose $h=\lambda u$ with $\lambda>0$ a
sufficiently small absolute constant. Consider angles
\[
 \theta_1=\pi/3+x,\quad
 \theta_2=\pi/3+y,\quad
 \theta_3=\pi/3-x-y,\qquad
 3h\le x\le4h,\quad h\le y\le2h.
\]
They are acute, strictly ordered, and their sines form a triple
$a$ with $D(a)=1$. Indeed the angles add to $\pi$ and the sine
rule gives these sides at circumdiameter one. We may take $\lambda$
small enough that $6h$ is less than both $u$ and the radius of
the box for the entire range $0<u<1-\rho$. The sine is
$1$-Lipschitz, so all triples are in $K$ with entries below
$\beta$. Also the cosine throughout the interval of angles may
be taken at least $1/4$.

Form a square grid of $\lceil\sqrt p\rceil$ points in each of the
two parameter intervals, endpoints included. Choose any $p$ distinct
grid points. Two points differ in some coordinate by at least
$h/(\lceil\sqrt p\rceil-1)\ge h/\sqrt p$. The corresponding
ordered triples differ by at least $h/(4\sqrt p)$ in Euclidean
distance. The minimum distance after permutations occurs in the
same ordering. To see this, expand the squared distance and
maximize the scalar product. Swapping an inverted pair cannot
decrease the scalar product with the decreasingly ordered triple.
Lemma~\ref{lem:bcurvature} applied to all orientations gives the
lower estimate with $c_0=\lambda^2/256$.

For the converse take the principal arcsines of the entries of
each triple. These are its three angles by acuteness and $D=1$.
There is a constant $L$ bounding the derivative of arcsine on
the coordinate interval of $K$. Each angle exceeds $\pi/3$ by
at most $Lu$, hence no angle falls below $\pi/3-2Lu$. Thus the
first two angles are in a square of side $3Lu$. Divide each axis
into $\lfloor\sqrt{p-1}\rfloor$ equal intervals, assigning shared
endpoints to just one interval. Two points occupy the same cell.
Their third angles differ by at most the sum of the two coordinate
differences. Using the Lipschitz bound on sine gives side triples
at distance $O(u/\sqrt p)$. The upper estimate of
Lemma~\ref{lem:bcurvature} for the identity permutations proves
the assertion.
\end{proof}

The upper estimate concerns what the format inequality certifies on
this patch. A specific product may have rank well below the format
bound. Also, $p$ remains fixed in limits using
\eqref{eq:brectlo}. The packing result alone does not give a rate at
which $p$ can grow with $n$ while retaining near-extremality.

\subsection{One binary array for each shape and size}

A near-extremizer for \eqref{eq:brectlo} need have no special
coefficients. To obtain an array independent of the field, we use
the orbit indicators of Kaski and Micha{\l}ek
\cite[Theorems~3 and 6]{BKM}, as in \cite[Corollary~8.1]{BRect}.
We reserve space for all the indicators before fixing the size of
the power. This removes a subpower enlargement from the final
rectangular dimensions.

For positive integers $d_1,d_2,d_3,q$ put $d=d_1d_2d_3$ and
$[r]=\{1,\ldots,r\}$. Index the three factors by words
$I_j\in[d_j]^q$. Define a histogram $\nu$ of a triple of words by
\[
 \nu(e_1,e_2,e_3)
 =\#\{i:\ (I_1(i),I_2(i),I_3(i))=(e_1,e_2,e_3)\}.
\]
It has $d$ entries, nonnegative integers of sum $q$. For each
possible histogram take $H_\nu$ to be the indicator array of triples
with that histogram. Introduce the direct sum
\[
 W(d_1,d_2,d_3;q)=\bigoplus_\nu H_\nu,\qquad
 M=\binom{q+d-1}{d-1}\le(q+1)^d .
\]
The $j$th dimension of $W$ is $M d_j^q$. In particular the direct
sum records the histogram in each leg and keeps the coefficients
in $\{0,1\}$.

\begin{lemma}[Simultaneous power restriction]\label{lem:histblocks}
Over any field and for every tensor $U$ of dimensions
$d_1,d_2,d_3$, the array $W$ restricts to $U^{\boxtimes q}$.
In particular
\[
 \Rk(W)\ge\Rk(U)^q.
\]
\end{lemma}
\begin{proof}
On the first leg of the $\nu$ summand multiply by
$\prod_{e:\nu(e)>0} U_e^{\nu(e)}$. Map the resulting copy of
each word basis on each leg to the common word basis, forgetting
the histogram. The resulting coefficient at a triple of words is
precisely the product of the $q$ entries of $U$ read from those
words. This is a restriction by three linear maps, and the identity
uses no interpolation in the field. Taking asymptotic ranks uses
monotonicity and the power rule. The latter follows by passing to
the subsequence of powers whose exponents are multiples of $q$
in the defining limit.
\end{proof}

For example, when $q=2$ there are $d$ histograms with a single
letter triple appearing twice and $\binom d2$ with two distinct
triples. A histogram of the second kind contributes in both word
orders. They occupy distinct entries of the indicator array, so
there is no coefficient two to invert or to lose in small
characteristic. The same observation accounts for every orbit
size at arbitrary $q$.

\begin{proposition}\label{prop:fixedblocks}
Let $a\in K$ with $D(a)=1$. For all sufficiently large integers $n$
there is a zero-one array $A_a(n)$ in $\mathcal T_n(a)$, specified
without using $\kk$, such that in each fixed field
\[
 \lim_{n\to\infty}\log_n\Rk(A_a(n))=1.
\]
\end{proposition}

\begin{proof}
Use natural logarithms and put $t=\log n$, $s=a_1+a_2+a_3$.
Choose the smaller integer base $b$ and repetition count $q$ by
\[
 b=\lfloor t^{1/(2s)}\rfloor,\qquad
 q=\left\lfloor\frac{t-t^{3/4}}{\log b}\right\rfloor,\qquad
 d_j=\lfloor b^{a_j}\rfloor .
\]
For large $n$, $b\ge2$, $q\ge1$ and $d\le\sqrt t$. Hence
\[
 \log M\le \sqrt t\log(q+1)=o(t^{3/4}),\qquad
 q\log b=t-t^{3/4}+O(\log t).
\]
The loss $t^{3/4}$ is chosen to dominate the logarithmic cost of
recording the histograms. Indeed for each leg
\[
 \log(Md_j^q)\le \log M+a_j(t-t^{3/4})\le a_j t
\]
eventually since $\min_j a_j>0$. Thus $A_a(n)=W(d_1,d_2,d_3;q)$
has the required dimensions. In particular the finite-scale
upper bound \eqref{eq:brectup} gives $\Rk(A_a(n))\le n$.

Apply Lemma~\ref{lem:histblocks} to every tensor of the format at
base $b$, extending by zeros when necessary. It follows that
\[
 \log_n\Rk(A_a(n))\ \ge\
 \frac{q\log b}{\log n}
 \sup_{0\ne U\in\mathcal T_b(a)}\log_b\Rk(U).
\]
The prefactor tends to one. The supremum tends to one by
\eqref{eq:brectlo} since $b\to\infty$. This argument does not
require finding a maximizer, either for a fixed $b$ or along a
subsequence.
\end{proof}

\subsection{Symmetry with an invertible slice}

Fix the triples of Proposition~\ref{prop:packingblocks}, using the
equilateral triple if $p=1$, and abbreviate
$A_s=A_{a^{(s)}}(n)$. The three individual dimensions of each
$A_s$ have sum at most $3n^\alpha$ for a common $\alpha<\beta$,
since there are only finitely many triples. In particular this sum
is at most $N-1$ for all sufficiently large $n$.

Take a vector space of dimension $N$ with a distinguished basis
vector $e_z$. Within the other $N-1$ positions choose disjoint
coordinate sets $E_1,E_2,E_3$ of the three sizes required by $A_s$.
The sets may vary with $s$. Embed $A_s$ using these coordinate sets
in the indicated order, and write $A_{s,\pi}$ for the array
obtained by permuting the legs by $\pi\in S_3$. Define
\begin{align*}
 S_s&=\sum_{\pi\in S_3}A_{s,\pi},\\
 J&=e_z^{\otimes 3}+\sum_{i\ne z}
 \bigl(e_i\otimes e_i\otimes e_z+
       e_i\otimes e_z\otimes e_i+
       e_z\otimes e_i\otimes e_i\bigr),\\
 B_s&=S_s+J.
\end{align*}
The sums here are ordinary sums within the common ambient space.

\begin{lemma}\label{lem:padblocks}
The arrays $B_s$ are symmetric and binary. They have a slice $I_N$
in every direction, and $A_s$ is a restriction of $B_s$. Moreover
\[
 \Rk(A_s)\le\Rk(B_s)\le 6\Rk(A_s)+3N.
\]
\end{lemma}
\begin{proof}
The six ordered boxes for $S_s$ are disjoint because their leg
labels are permutations of three disjoint sets. None meets a basis
triple using $z$. Each entry of $J$ occurs once, including the
entry at $(z,z,z)$. This proves binarity without any division by
the order of a group. Symmetry follows directly from the sums.
Fixing the third index at $z$ gives the identity matrix including
the $z$ coordinate. This matrix is a submatrix of the first and
second flattenings, up to a transpose. Symmetry supplies full rank
in the last flattening as well.

Projecting the three legs onto $E_1,E_2,E_3$ in that order kills
$J$ and the other five boxes. This gives the lower bound. Each
$A_{s,\pi}$ has the same asymptotic rank as $A_s$ by invariance of
ordinary rank under permutations and zero extension, applied to
all powers. The displayed expression for $J$ costs $3N-2$ pure
summands. Subadditivity on ordinary sums gives the upper estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
The first two claims follow from Lemma~\ref{lem:padblocks} and
Proposition~\ref{prop:fixedblocks}. Fix $s\ne t$. On dropping the
zero coordinates the product $A_{s,\pi}\boxtimes A_{t,\tau}$
has format bounded by the triple
$\pi a^{(s)}+\tau a^{(t)}$ at base $n$, with the permutations
understood as acting on the dimensions. Thus
\[
 \Rk(A_{s,\pi}\boxtimes A_{t,\tau})
 \le n^{D(\pi a^{(s)}+\tau a^{(t)})}
 \le n^{2-c_\beta/p},\qquad
 c_\beta=c_0(\beta-\rho)^2 .
\]
Here the permuted midpoint is in $K$ and the sum is a positive
multiple of it. Expanding the grouped product of the two ordinary
sums and adding the costs bounds $\Rk(S_s\boxtimes S_t)$ by
$36n^{2-c_\beta/p}$. For terms involving $J$ we use only
submultiplicativity. Each of $S_s\boxtimes J$ and
$J\boxtimes S_t$ has asymptotic rank at most $6n\cdot3N$, and
$J\boxtimes J$ costs at most $9N^2$. Combining these estimates gives
the third assertion. Since $N=O(n^\beta)$ and $\beta<1$, dividing
by the two individual ranks gives the claimed decay.
\end{proof}

In particular, the padding never needs to satisfy a strict
rectangular inequality with any of the blocks. Its ordinary rank
is small enough to absorb even the cost of pairing it with an
array of full individual asymptotic rank. This distinction is
useful when a geometric construction adds further terms.

\subsection{How much spectral information survives perturbation?}

We record a stability consequence in which the two cost scales can
be chosen separately. It explains why ordinary-rank estimates suffice
even for questions involving the entire spectrum. In this statement
the tensors compared by ordinary addition are placed in a common
format by zero extension. We write $\operatorname{rk}$ for ordinary
rank.

\begin{proposition}\label{prop:stableblocks}
Suppose nonzero tensors $V_s$ have ranks $r_s=\Rk(V_s)$ and
$W_s=V_s+E_s$ with $\operatorname{rk}(E_s)\le\epsilon_s r_s$,
where $0\le\epsilon_s<1$. Put
$\gamma_{st}=\Rk(V_s\boxtimes V_t)/(r_s r_t)$ for distinct indices.
Then $W_s\ne0$ and
\begin{align*}
 |\Rk(W_s)-r_s|&\le\epsilon_s r_s,\\
 \sup_F|h_{W_s}(F)-h_{V_s}(F)|&\le2\epsilon_s,\\
 \frac{\Rk(W_s\boxtimes W_t)}{\Rk(W_s)\Rk(W_t)}
 &\le\gamma_{st}+2\epsilon_s+2\epsilon_t.
\end{align*}
In particular, perturbations of the blocks in
Theorem~\ref{thm:blocks} of ordinary rank $O(n^\xi)$, $\xi<1$,
retain a normalized mixed bound of
$n^{-\min\{\delta,1-\xi\}+o(1)}$.
\end{proposition}

\begin{proof}
The inequalities $F(W_s)\le F(V_s)+F(E_s)$ and
$F(V_s)\le F(W_s)+F(-E_s)$ imply
$|F(W_s)-F(V_s)|\le\epsilon_s r_s$ since multiplication by $-1$
is invertible over every field. Maximizing gives the rank estimate
and hence nonvanishing. For the normalized estimate insert
$F(W_s)/r_s$ between the two functions. The error from the change
of denominator is
\[
 h_{W_s}(F)\frac{|r_s-\Rk(W_s)|}{r_s}\le\epsilon_s.
\]
The error from the change of numerator is bounded by the same
quantity $\epsilon_s$. Products of functions with values in $[0,1]$
change by at most the sum of the individual errors, so
\eqref{eq:crossheight} proves the last bound.
\end{proof}

It is also useful to express the separation directly as a statement
about sets of values. Put
\[
 \mathcal H=\{(h_{V_1}(F),\ldots,h_{V_p}(F)): F
       \text{ a spectral point}\},\qquad
 \mathcal E=\{e_1,\ldots,e_p\}\subset[0,1]^p .
\]
For a subset $C$ of the cube let
$\downarrow C=\{x\in[0,1]^p:x\le y\text{ coordinatewise for some }
 y\in C\}$. A function increasing in each coordinate has the same
supremum on $C$ and $\downarrow C$.

\begin{corollary}\label{cor:axesblocks}
For the original tensors of Proposition~\ref{prop:stableblocks}
let $\gamma=\max_{s\ne t}\gamma_{st}$, taking zero for one tensor.
Then
\[
 \downarrow\mathcal E\subseteq\downarrow\mathcal H
 \subseteq
 \{x\in[0,1]^p:\operatorname{dist}_\infty
       (x,\downarrow\mathcal E)\le\sqrt\gamma\}.
\]
Moreover $\mathcal H$ itself meets the closed ball of radius
$\gamma$ in the maximum norm about each $e_s$.
\end{corollary}

\begin{proof}
A spectral point maximizing on $V_s$ gives coordinate $s$ equal
to one. Every other coordinate is then at most $\gamma$ by
\eqref{eq:crossheight}. This proves the assertion about balls
and the first inclusion. For any $x\in\downarrow\mathcal H$ we
have $x_s x_t\le\gamma$ for $s\ne t$. Keeping a largest coordinate
and setting the others to zero moves $x$ by at most $\sqrt\gamma$
in maximum norm.
\end{proof}

Thus the downward closed sets of normalized spectral values of
the arrays converge to the union of the coordinate segments. This
does not assert that every point on a segment is a limit of actual
spectral evaluations. For increasing objective functions the stated
inclusions already give what is needed. For instance if $f$ is
increasing and $L$-Lipschitz for the maximum norm on the cube, then
\[
 0\le \sup_{h\in\mathcal H} f(h)-\max_s f(e_s)
      \le L\sqrt{\gamma}.
\]
The lower bound uses only the presence of a maximizer in each
coordinate. The upper bound uses all pairwise products and remains
valid when a different point maximizes every objective under
consideration.

\section{Realizing finite arrays of evaluations}

For a tuple $T$, write the evaluation row as
$F(T)=\allowbreak(F(T_1),\ldots,F(T_m))$. The entries share a functional, so
maximizing them independently may lose essential information.
For a compact nonempty set $X$ in the nonnegative orthant write
\[
 D(X)=\{z\in\mathbb R_{\geq0}^m:
             z_i\le x_i\text{ for all }i\text{ for some }x\in X\}.
\]
This downward closure is compact by projection from a compact set of
pairs. Every continuous coordinatewise nondecreasing function has the
same maximum on $D(X)$ as on $X$. We will approximate such sets by
downward closures of spectral images.

\subsection{An estimate before taking limits}

Consider nonzero three-tensors $B_1,\ldots,B_p$ over $\kk$ and put
\[
 r_s=\Rk(B_s),\qquad
 \eta=\max_{s\ne t}\frac{\Rk(B_s\boxtimes B_t)}{r_s r_t}.
\]
For $p=1$ take $\eta=0$. Always $0\le\eta\le1$.
The normalization $r_s$ calibrates a block against its own best spectral
evaluation. A second normalization $L$ fixes a common unit for all outputs.

\begin{lemma}[Rounding and uniform control]\label{lem:round}
Let $x_1,\ldots,x_p$ be nonnegative rows of length $m$,
$M=\max_{s,i}x_{si}$ and $L>0$. Form tensors
\[
 k_{si}=\left\lfloor \frac{Lx_{si}}{r_s}\right\rfloor,\qquad
 C_i=\bigoplus_{s=1}^p\bigoplus_{j=1}^{k_{si}}B_s .
\]
Empty sums denote zero. Set $\rho=\max_s r_s/L$. Then
\begin{enumerate}
\item For every $F\in\Delta$ there is a single $s$ such that
$F(C_i)/L\le x_{si}+(p-1)M\sqrt\eta$ for every $i$.
\item For each $s$ there exists $F_s\in\Delta$ such that for all $i$
\[
 x_{si}-\rho\ \le\ F_s(C_i)/L\ \le\
 x_{si}+(p-1)M\eta .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $y_s=F(B_s)/r_s$. Duality \cite{Strassen} gives $0\le y_s\le1$.
Multiplicativity gives
\[
 y_sy_t=\frac{F(B_s\boxtimes B_t)}{r_s r_t}
       \le\eta\qquad(s\ne t).
\]
At most one coordinate can exceed $\sqrt\eta$. Choose $s$ maximizing
$y_s$. Since
\[
 \frac{F(C_i)}{L}
   =\sum_{t=1}^p\frac{k_{ti}r_t}{L}y_t,\qquad
 0\le\frac{k_{ti}r_t}{L}\le x_{ti},
\]
the first claim follows. For the second take a maximizer for $B_s$,
so $y_s=1$ and every other $y_t$ is at most $\eta$. The rounding loss
in the $s$ term is at most $r_s/L$. Every remaining summand is
nonnegative and bounded by $M\eta$.
\end{proof}

\begin{corollary}[Perturbations]\label{cor:arrayerror}
Suppose $|F(T_i)-F(C_i)|\le L\tau$ for all $F\in\Delta$ and all $i$.
In the sup norm the Hausdorff distance between
\[
 D(\{F(T)/L:F\in\Delta\})\quad\text{and}\quad
 D(\{x_1,\ldots,x_p\})
\]
is at most $\epsilon=\tau+\rho+(p-1)M\sqrt\eta$.
If $\phi$ is continuous and coordinatewise nondecreasing on the
nonnegative orthant, then
\[
 \left|\max_{F\in\Delta}\phi(F(T)/L)-\max_s\phi(x_s)\right|
 \le \omega_\phi(\epsilon),
\]
where $\omega_\phi$ is the modulus of continuity on $[0,M+\epsilon]^m$
in that norm.
\end{corollary}

\begin{proof}
Given a point dominated by $F(T)/L$, take its coordinatewise minimum
with the row supplied by the first assertion of Lemma~\ref{lem:round}.
This moves the point by at most $\epsilon$ and lands in the second
downward closure. Reverse the procedure using $F_s$ for a row
dominating an element of the second set. Compare the two maxima at
maximizing points of each compact set in turn.
\end{proof}

After zero extension to common spaces it suffices that the ordinary rank
of $T_i-C_i$ be at most $L\tau$. Fold a direct sum in each direction.
Zero extension itself has no effect since inclusion and projection are
both restrictions.
\subsection{Passage to tensors of equal side}

\begin{theorem}[Finite realization]\label{thm:rows}
Let $x_1,\ldots,x_p$ be a nonempty list in $\mathbb R_{\ge0}^m$
such that $\max_s x_{si}>0$ for each $i$. Suppose $p$
sequences of blocks $B_s=B_s(n)$ satisfy
\[
 r_s=n^{1+o(1)},\qquad \eta=o(1)
\]
in cubic formats of sides $n^{\beta+o(1)}$ for a common $0<\beta<1$.
There are direct sums $C_i$ of these blocks, of sides $n^{\beta+o(1)}$,
and a common $L=n^{1+o(1)}$ for which
\begin{equation}\label{eq:rowlim}
 \lim_{n\to\infty}\max_{F\in\Delta}\phi(F(C)/L)=\max_s\phi(x_s)
\end{equation}
for every continuous coordinatewise nondecreasing $\phi$ on the
nonnegative orthant. Every prescribed row is itself approached by
normalized evaluation rows. Both conclusions persist under uniform
$o(L)$ changes of the spectral evaluations.

In particular for each $\sqrt3/2<\beta<1$ we can take symmetric,
concise, zero-one inputs $T_i$ of a common side $N=n^{\beta+o(1)}$
satisfying these conclusions over any fixed field. Then
\[
 \frac{\Rk(T_i)}{L}\longrightarrow \max_s x_{si},\qquad
 \frac{\log\Rk(T_i)}{\log N}\longrightarrow\frac1\beta .
\]
\end{theorem}

\begin{proof}
Take $L=\lceil(\log n)\max_s r_s\rceil$ with $n\ge 3$. Then
$\rho\le1/\log n$, while each multiplicity $k_{si}$ is at most
$n^{o(1)}$ because there are finitely many $r_s$, all of exponent one.
In each column a positive entry supplies at least one block eventually.
Thus summing the sides in a column gives the asserted exponent $\beta$.
Corollary~\ref{cor:arrayerror} applies with $\epsilon\to0$, using
uniform continuity on $[0,M+1]^m$ for large $n$.
The individual rows are approached at the points $F_s$ of
Lemma~\ref{lem:round}.

For the last assertion take the blocks of Theorem~\ref{thm:blocks}.
If only one is required we may discard a second block. Let $N$ be the
largest side in the resulting list of direct sums. To each sum of side
$N_i$ append $N-N_i$ disjoint scalar units. This raises every evaluation
by exactly $N-N_i\le N=o(L)$. Direct sums preserve symmetry and binary
entries in the concatenated bases. Full flattening ranks persist since
the row spaces of the separate flattenings use disjoint columns and
each diagonal unit supplies one further independent row. Applying
\eqref{eq:rowlim} to the coordinate projections and using the positivity
of the column maxima gives the logarithmic limits.
\end{proof}

The multiplicities use actual asymptotic ranks as real parameters.
This gives existence of finite witnesses without requiring an algorithm
to compute their entries from a prescribed tolerance.

\section{Which weighted sums of ranks are universally ordered?}
\label{sec:criterion}

Write $\mathbb N_0=\{0,1,\ldots\}$.
For $\alpha\in\mathbb N_0^m$, let $T^\alpha$ be the grouped product
of $\alpha_i$ copies of $T_i$ for each $i$. The product of no factors
is the scalar unit. For $P=\sum_\alpha p_\alpha X^\alpha$ with
$p_\alpha\in\mathbb N_0$, the tensor $P(T)$ is the direct sum of
$p_\alpha$ independent copies of $T^\alpha$ over all $\alpha$.
Even over a field of positive characteristic the coefficient counts
copies. For example $2X$ evaluates to $T_1\oplus T_1$ in characteristic
two. The fundamental identity is
\begin{equation}\label{eq:polymax}
 \Rk(P(T))=\max_{F\in\Delta}P(F(T)).
\end{equation}
Indeed the polynomial evaluation commutes with each semiring
homomorphism, and spectral duality then takes the maximum.

\begin{theorem}[Finite scalar criterion]\label{thm:scalar}
Let $a,b,m\ge1$. Let $P_1,\ldots,P_a,Q_1,\ldots,Q_b$ be polynomials
in $m$ variables with nonnegative integer coefficients, homogeneous
of a common positive degree $d$. Allow zero polynomials. For weights
$u_i,v_j\in\mathbb R_{\ge0}$ the following are equivalent.
\begin{enumerate}
\item For every tuple of three-tensors over $\kk$,
\begin{equation}\label{eq:rankineq}
 \sum_{i=1}^a u_i\Rk(P_i(T))\le
 \sum_{j=1}^b v_j\Rk(Q_j(T)).
\end{equation}
\item For all $x_1,\ldots,x_a\in\mathbb R_{\ge0}^m$,
\begin{equation}\label{eq:scalarineq}
 \sum_{i=1}^a u_i\max_{1\le s\le a}P_i(x_s)\le
 \sum_{j=1}^b v_j\max_{1\le s\le a}Q_j(x_s).
\end{equation}
\item Inequality~\eqref{eq:rankineq} holds on symmetric concise
zero-one tensors of common side. One may further impose any fixed
lower cutoff on the side and require each logarithmic rank exponent
to lie within any fixed positive tolerance of $2/\sqrt3$.
\end{enumerate}
\end{theorem}

\begin{proof}
Assume the scalar inequality. Fix a tensor tuple. For each $i$
choose $F_i$ attaining \eqref{eq:polymax} for $P_i$, and use
$x_i=F_i(T)$. The left side is exactly the left side of
\eqref{eq:rankineq}. The maximum of each $Q_j$ on the selected rows
is at most its maximum on all spectral rows. The right weights are
nonnegative, so this proves the first assertion. The first implies the
third by restriction.

Suppose now that \eqref{eq:scalarineq} fails. By continuity of the
difference of the two sides, adding a sufficiently small positive
constant to every entry keeps the violation strict. Choose
$\beta>\sqrt3/2$ below one with $1/\beta$ strictly inside the required
tolerance. Use Theorem~\ref{thm:rows} on the perturbed rows. For each
polynomial in the list,
\[
 \frac{\Rk(P(T))}{L^d}
   =\max_{F\in\Delta}P(F(T)/L)
   \longrightarrow\max_s P(x_s),
\]
where $x_s$ now denotes the perturbed row. All terms have the same
denominator. The strict scalar violation therefore gives a strict
tensor violation for every sufficiently large scale, contradicting the
third assertion.
\end{proof}

The field disappears in \eqref{eq:scalarineq}. This proves independence
of the truth value across fields. The choices of the tensors, the
multiplicities, and the spectral points may depend on the field.
The use of a finite list of maximizing points works without homogeneity.
The return from large tensor tuples to the unscaled inequality needs a
common degree.
\subsection{A sharp constant with an auxiliary constraint}

For nonzero $A,B$ set $S=A\oplus B$ and consider
\[
 \Rk(A)\Rk(S)
 \ \le\ c\,
 \Rk\bigl((A\boxtimes A)\oplus(A\boxtimes B)\bigr).
\]
The product outside the rank on the left falls outside the literal
syntax of Theorem~\ref{thm:scalar}. Without a relation between the
two ranks there is no finite universal $c$. Indeed the rows $(1,0)$
and $(0,t)$ give normalized left value $t$ for $t\ge1$ and normalized
right value $1$ before multiplication by $c$. Theorem~\ref{thm:rows}
realizes this ratio in the limit for each fixed $t$.

If $\Rk(B)\le\Rk(A)$, a first bound is $2$ by subadditivity and
the first summand on the right. Put $r=\Rk(A)$ and
$t=\Rk(S)/r\in[1,2]$. At a point maximizing $S$ the first coordinate
is at least $(t-1)r$. The right rank is therefore at least
$r^2\max(1,t(t-1))$. Consequently the ratio is at most
\[
 \max_{1\le t\le 2}\frac{t}{\max(1,t(t-1))}
     =\frac{1+\sqrt5}{2}.
\]
Indeed the expression increases as $t$ and then decreases as $1/(t-1)$.
For sharpness take rows $(1,0)$ and $(z,1-\delta)$ with
$0<\delta<1$ and $z(z+1-\delta)=1$, $z>0$.
Then $z<1$, and both rows give right value one. The ratio approaches
$z+1-\delta$ by Theorem~\ref{thm:rows}. The rank constraint holds
strictly at the row level and therefore eventually on the realizing
tuples. Sending $\delta$ to zero gives the golden ratio.

\section{All joint limits of normalized mixed powers}

Fix a tuple of nonzero tensors and write
\[
 c_\alpha(T)=
 \frac{\Rk(T^\alpha)}{\prod_{i=1}^m\Rk(T_i)^{\alpha_i}},
 \qquad
 z_i(F)=\frac{F(T_i)}{\Rk(T_i)}.
\]
A nonzero tensor restricts to the scalar unit. Hence
$0<z_i(F)\le1$, and
\[
 c_\alpha(T)=\max_{F\in\Delta}z(F)^\alpha.
\]
The convention $x^0=1$ also at $x=0$ makes each monomial continuous
on the closed cube. In particular $c_{e_i}(T)=1$ for each coordinate
unit vector $e_i$.

\begin{theorem}[Mixed-power profiles]\label{thm:profiles}
Let $\mathcal A\subseteq\mathbb N_0^m\setminus\{0\}$ contain all
coordinate vectors. A function $c\colon\mathcal A\to[0,1]$ is a pointwise
limit of $c_\alpha(T)$ along one sequence of tuples if and only if
$c_{e_i}=1$ for all $i$ and there is a nonempty compact set
$X\subseteq[0,1]^m$ with
\begin{equation}\label{eq:profile}
 c_\alpha=\max_{x\in X} x^\alpha
 \qquad (\alpha\in\mathcal A).
\end{equation}
For finite $\mathcal A$ one can take at most $|\mathcal A|$ rows.
All limits can be obtained on symmetric concise zero-one tuples of
common side tending to infinity and individual logarithmic rank
exponents tending to $2/\sqrt3$.
\end{theorem}
\begin{proof}
Suppose $T(n)$ has the prescribed limits. For every $\alpha$ choose
at each $n$ a maximizing normalized row $z_{\alpha,n}$. Compactness
of the cube and countability of $\mathcal A$ give a diagonal subsequence
along which all these rows converge, say to $x_\alpha$. For every
$\gamma$ we have
\[
 z_{\alpha,n}^{\gamma}\le c_\gamma(T(n)),\qquad
 z_{\alpha,n}^{\alpha}=c_\alpha(T(n)).
\]
Passing to the limit gives all upper bounds with equality at the
designated index. These bounds survive closure by continuity. Take
the closure of the $x_\alpha$ as $X$.

Now assume \eqref{eq:profile}. Choose increasing finite sets
$\mathcal A_j$ exhausting $\mathcal A$, each containing all coordinate
vectors. For every $\alpha\in\mathcal A_j$ choose a maximizing row in
$X$. The coordinate maxima on this list are one. At fixed $j$ use
Theorem~\ref{thm:rows} for this list. For each $\gamma\in\mathcal A_j$
the numerator and denominator in
\[
 c_\gamma(T)=
 \frac{\Rk(T^\gamma)/L^{\sum_i\gamma_i}}
      {\prod_i(\Rk(T_i)/L)^{\gamma_i}}
\]
converge respectively to $c_\gamma$ and one. Choose $\beta_j$
with $|1/\beta_j-2/\sqrt3|<1/(2j)$ in the interval of that theorem.
Take the scale sufficiently large that every error in these finitely
many ratios is below $1/j$, that the side exceeds $j$, and that each
logarithmic exponent is within $1/(2j)$ of $1/\beta_j$. These choices
give a single sequence with all desired limits.
\end{proof}

\subsection{Positive data and the boundary}

For finite $\mathcal A$ and strictly positive proposed profile with
$c_{e_i}=1$, put $h_\alpha=-\log c_\alpha$. The condition is exactly
the feasibility, for every $\alpha$, of
\[
 u_\alpha\ge0,\qquad
 \alpha\cdot u_\alpha=h_\alpha,\qquad
 \gamma\cdot u_\alpha\ge h_\gamma\quad(\gamma\in\mathcal A).
\]
Indeed take a maximizing row for $\alpha$. Any zero coordinate lies
outside its support. Replacing zeros by sufficiently small positive
numbers leaves the designated value unchanged. Any affected monomial
formerly had value zero and has a positive upper bound, so finitely many
such constraints allow simultaneous replacement. Take negative
logarithms. Conversely the rows $\exp(-u_\alpha)$ give the profile.

For zero data let $\mathcal K$ be a family of subsets of
$\{1,\ldots,m\}$ closed under taking subsets and containing all
singletons. Use the incidence vectors of its maximal members as rows.
The resulting limit is one exactly on monomials whose support belongs
to $\mathcal K$, and zero elsewhere. Conversely the supports with
positive limiting value in any full profile, together with the empty
set, form such a family by \eqref{eq:profile}. Thus the vanishing
pattern alone can encode any simplicial complex on the inputs.

Even the positive pair values have considerable freedom. Given
arbitrary $p_{ij}\in[0,1]$ for $i<j$, include the unit rows and a row
for each pair supported within that pair, with both entries equal to
$\sqrt{p_{ij}}$. This gives $c_{e_i+e_j}=p_{ij}$ and vanishing
limits on every monomial involving at least three inputs.
For example, $p_{12}=p_{23}=1$, $p_{13}=0$ gives a symmetric matrix
with unit diagonal and determinant $-1$. Positive semidefiniteness
can thus fail even on actual finite tuples by continuity.

\section{Sharp inference from mixed products}

\begin{theorem}[Fractional packing]\label{thm:inference}
Let $E$ be a finite list of exponents supported on at least two
coordinates each. Prescribe $0<b_\alpha\le1$ for $\alpha\in E$.
For every nonzero nonnegative integral $\gamma$,
\[
 \sup_{T:\,c_\alpha(T)\le b_\alpha\ (\alpha\in E)} c_\gamma(T)
 =
 \min_{\substack{\lambda\ge0\\\sum_{\alpha\in E}
                     \lambda_\alpha\alpha\le\gamma}}
       \prod_{\alpha\in E}b_\alpha^{\lambda_\alpha}.
\]
The supremum over nonzero input tensors is unchanged by the format
restrictions of Theorem~\ref{thm:scalar}.
\end{theorem}

\begin{proof}
Every normalized spectral row $z$ has entries in $(0,1]$. Thus for
every feasible packing,
\[
 z^\gamma\le\prod_{\alpha\in E}(z^\alpha)^{\lambda_\alpha}
 \le\prod_{\alpha\in E} b_\alpha^{\lambda_\alpha}.
\]
Take the maximum over rows. For equality put $h_\alpha=-\log b_\alpha$.
The packing region is compact because each exponent consumes a
positive amount of at least one coordinate. By linear programming
duality \cite[Ch.~5]{CConvex}, the maximum of $\lambda\cdot h$ equals
\[
 \min\{\gamma\cdot u:u\ge0,\ \alpha\cdot u\ge h_\alpha
                    \text{ for all }\alpha\in E\}.
\]
Both programs are feasible by taking $\lambda=0$ and $u$ sufficiently
large, respectively. Take a minimizing $u$ and use the row
$x_i=\exp(-u_i-\delta)$ with $\delta>0$. Add all coordinate unit rows.
These normalize the columns without contributing to any constrained
monomial. Every constraint holds strictly on the resulting array,
and the target is at least $\exp(-\gamma\cdot u-\delta\sum_i\gamma_i)$.
Apply Theorem~\ref{thm:profiles} to the finite list of indices including
the coordinate vectors. Eventually actual tuples meet the given weak
constraints, and the supremum is at least the displayed target for
every $\delta>0$. Send $\delta$ to zero.
\end{proof}

For three inputs with all three pair bounds equal to $b$, the sharp
triple bound is $b^{3/2}$. Assigning weight $1/2$ to each pair consumes
one unit of each coordinate. Summing the capacities shows that no
greater total weight is possible. Integral selection of disjoint pairs
would only give $b$. The rows $(\sqrt b,\sqrt b,\sqrt b)$ and the
three unit rows explain the fractional improvement. The small
perturbation in the proof is needed when passing from a limiting
profile to tuples satisfying the actual constraints.

\section{Multiplicative comparisons and finite experiments}

For vectors $\alpha_j,\beta_\ell$ in $\mathbb N_0^m$ and nonnegative
real weights $a_j,b_\ell$, put $A_j=a_j\alpha_j$, $B_\ell=b_\ell\beta_\ell$.
We assume balance
\begin{equation}\label{eq:balanced}
 \sum_{j=1}^s A_j=\sum_{\ell=1}^t B_\ell=w,\qquad s,t\ge1 .
\end{equation}
This condition cancels powers of the separate ranks. It also makes a
comparison of experiments possible. Delete coordinates $i$ with $w_i=0$
and divide each remaining coordinate by $w_i$. The matrices with columns
$A_j$ and $B_\ell$ become row-stochastic. For a hidden state $i$, their
rows are the distributions of two possible observations. A stochastic
postprocessing of the second observation simulates the first if its
output has the correct distribution for every state.

\begin{theorem}[Balanced comparison]\label{thm:balance}
Under \eqref{eq:balanced} the following are equivalent.
\begin{enumerate}
\item For all nonzero inputs,
\[
 \prod_{j=1}^s\Rk(T^{\alpha_j})^{a_j}
 \le\prod_{\ell=1}^t\Rk(T^{\beta_\ell})^{b_\ell}.
\]
\item For every list $u_1,\ldots,u_s$ in $\mathbb R_{\ge0}^m$,
\[
 \sum_j\min_k A_j\cdot u_k\ \ge\
 \sum_\ell\min_k B_\ell\cdot u_k .
\]
\item There exist $p_{\ell j}\ge0$ with $\sum_j p_{\ell j}=1$
for every $\ell$, and $A_j=\sum_\ell p_{\ell j} B_\ell$ for every $j$.
\end{enumerate}
If the first assertion fails, the ratio of its left side to its right
side is unbounded even under the restrictions of
Theorem~\ref{thm:scalar}.
\end{theorem}

\begin{proof}
Suppose the second assertion holds. After cancellation of the separate
ranks and taking negative logarithms, the desired inequality is the
second assertion with minima over the entire set
$\{(-\log z_i(F))_i:F\in\Delta\}$. Choose one minimizing row per left
term. On that list the left minima stay fixed while the right minima
can only increase. This proves the implication.

Conversely suppose the second assertion fails with right sum exceeding
the left by $\delta>0$. Subtract from all $u_k$ the vector of coordinate
minima. This keeps the rows nonnegative, makes each column minimum
zero, and preserves the difference by \eqref{eq:balanced}. For $q>0$
take the rows $\exp(-qu_k)$ entrywise, using the shifted list.
Each column has maximum one. For these rows the ratio of products of
the monomial maxima with the indicated outer weights is
$\exp(q\delta)$. By Theorem~\ref{thm:profiles} applied to the nonzero
exponents and coordinate vectors, actual normalized ranks approach the
required maxima. Exponent zero has value one throughout. All denominator
limits are positive for fixed $q$. Balance cancels the normalization,
so actual ratios approach $\exp(q\delta)$ with the prescribed format
restrictions. Now let $q$ increase.

For the third assertion observe that $f(v)=\min_k v\cdot u_k$ is
superadditive and positively homogeneous. Hence
$f(A_j)\ge\sum_\ell p_{\ell j}f(B_\ell)$, proving the second assertion
after summing. Conversely let $K$ be the compact convex set of arrays
$(\sum_\ell p_{\ell j} B_\ell)_j$ obtained by all stochastic choices.
If $(A_j)_j$ lies outside $K$, strict separation provides vectors $u_j$
with
\[
 \sum_j A_j\cdot u_j<
 \min_{Y\in K}\sum_j Y_j\cdot u_j
   =\sum_\ell\min_j B_\ell\cdot u_j .
\]
The equality follows by routing each $\ell$ to a minimizing $j$.
Add the same vector to each $u_j$ to obtain nonnegative entries.
Balance preserves the strict inequality. Replacing each left evaluation
by the minimum over all $u_k$ can only lower that sum, contradicting
the second assertion.
\end{proof}

The last equivalence is the finite Blackwell comparison of experiments
\cite{CBlackwell}. After normalization, $w_i/\sum_i w_i$ is a prior
when $w\ne0$, and the entries of $u_k$ are losses for action $k$.
The sums of minima divided by $\sum_i w_i$ are the respective optimal
Bayes risks. The proof gives the precise action count directly.
If $w=0$ every column is zero and the allocation is automatic.

\subsection{Certificates and an example}

For rational weights the stochastic allocation is a rational linear
feasibility problem. Failure also admits a rational certificate.
Choose $u_j\ge0$ and variables $d_\ell$ satisfying
\[
 d_\ell\le B_\ell\cdot u_j\quad(\ell,j),\qquad
 \sum_\ell d_\ell-\sum_j A_j\cdot u_j\ge1 .
\]
The separating inequality above can be scaled to give feasibility.
Conversely a feasible point directly contradicts the second assertion.
Any feasible real system here admits a rational solution by elimination
over the rationals. Clearing denominators gives integral $u_j$ with a
gap at least one. Using $q=\log 2$ then gives dyadic scalar rows and
limiting ratio at least two. This supplies a numerical margin without
any computation of the asymptotic rank of a specific tensor.

For instance take $A_1=(2,1)$, $A_2=(1,2)$ and $B_1=(3,0)$,
$B_2=(0,3)$, with unit weights. Routing each observation to its own
index with probability $2/3$ and to the other with probability $1/3$
proves
\[
 \Rk(T_1^2\boxtimes T_2)\Rk(T_1\boxtimes T_2^2)
 \le \Rk(T_1)^3\Rk(T_2)^3 .
\]
For the reverse comparison take losses $(0,1)$ and $(1,0)$.
The pure columns have total minimum zero and the mixed columns total
minimum two. Rows $(1,1/2)$ and $(1/2,1)$ yield a limiting reverse
ratio four. Both products use each input three times. Their order is
governed by how those occurrences are grouped.

\section{Recovering polynomial ranks from mixed powers}

Fix nonzero tensors $T_1,\ldots,T_m$. Knowing all the mixed powers
also determines the ranks of expressions containing direct sums.
Here even the homogeneity assumption can be dropped. To state the
formula, put $h(\alpha)=\log\Rk(T^\alpha)$ for integer exponents
and $h(0)=0$. Write $r_i=\Rk(T_i)$. The function
\[
 h(x)=\max_{F\in\Delta}\sum_i x_i\log F(T_i)
 \qquad(x\in\mathbb R_{\ge0}^m)
\]
agrees with the given values by duality. It is convex, positively
homogeneous, and satisfies
\[
 |h(x)-h(y)|\le\sum_i|x_i-y_i|\log r_i .
\]
Indeed every coordinate of the log evaluation lies between zero and
$\log r_i$. Homogeneity determines every rational value from an integral
one by clearing denominators. Continuity then determines the function
on the entire orthant.

\begin{theorem}[Entropy reconstruction]\label{thm:entropy}
For $P=\sum_{j=1}^s a_j X^{\alpha_j}$ with $a_j$ positive integers,
$s\ge1$, let $\mathcal P_s$ be the probability simplex on $s$ points.
Then
\[
 \log\Rk(P(T))=
 \max_{p\in\mathcal P_s}
 \left\{ H(p)+\sum_jp_j\log a_j+
 h\left(\sum_jp_j\alpha_j\right)\right\},
\]
where $H(p)=-\sum_j p_j\log p_j$ and $0\log0=0$. Replacing $h$ by a continuous approximation of
uniform error at most $\epsilon$ on the convex hull of the exponents
changes the result by at most $\epsilon$.
\end{theorem}

\begin{proof}
For each $F$ set $d_j=a_j\prod_i F(T_i)^{(\alpha_j)_i}$,
$D=\sum_j d_j$, and $q_j=d_j/D$. All are positive. The elementary
entropy identity underlying log-sum-exp duality
\cite[Example~3.25]{CConvex} is
\[
 \log D-H(p)-\sum_jp_j\log d_j
   =\sum_{j:p_j>0}p_j\log(p_j/q_j)\ge0 .
\]
Indeed $\log z\le z-1$ applied to $q_j/p_j$ bounds the last sum
below by $1-\sum_{j:p_j>0}q_j$. Equality holds at $p=q$. Take the
maximum over $F$ of the formula for $\log D$ and exchange the two
maxima over a compact product. At fixed $p$ the terms involving $F$
give exactly the indicated value of $h$. Equation~\eqref{eq:polymax}
proves the formula. The approximation assertion follows by comparing
the two objectives at the same $p$.
\end{proof}

For $P=X_1+X_2$ the reconstruction takes the explicit form
\[
 \log\Rk(T_1\oplus T_2)=
 \max_{0\le t\le1}\{H(t,1-t)+h(t,1-t)\}.
\]
The support function $h$ is convex on this line while entropy is
concave. The formula alone gives no guarantee that a local maximum is
global. Nonetheless one can approximate it uniformly by a finite list
of tensor powers of a single degree, as follows.

\begin{corollary}[A finite mesh]\label{cor:mesh}
Take $k\ge s$ and restrict the maximum in Theorem~\ref{thm:entropy}
to probability vectors with denominator $k$. Put
\[
 M=\max_j\left(\log a_j+\sum_i(\alpha_j)_i\log r_i\right).
\]
The loss is at most $s(2+\log k+M)/k$. The restricted maximum
uses only ranks of $T^{\sum_j l_j\alpha_j}$ with $l_j\in\mathbb N_0$
and $\sum_j l_j=k$.
\end{corollary}

\begin{proof}
Round each $kp_j$ down, and assign one extra unit to as many of the
largest fractional remainders as needed to restore the sum $k$.
The change of each probability is at most $1/k$. For fixed $F$ the
linear part of the entropy objective has coefficients $\log d_j$ in
$[0,M]$, hence changes by at most $sM/k$ even after maximization in
$F$. For $g(t)=-t\log t$ the absolute derivative on $(0,1]$ is bounded
by $1-\log t$, a decreasing integrable function. An interval of length
at most $1/k$ therefore contributes at most
$\int_0^{1/k}(1-\log t)\,dt=(2+\log k)/k$. Sum over the $s$ entries
and apply the estimate to an optimizer. Homogeneity evaluates $h$ at
the rounded point from the indicated integer powers.
\end{proof}

This reconstruction is relative to mixed-rank data. In particular a
finite mesh still requires the asymptotic ranks at its mesh points.
The finite scalar criterion addresses universal inequalities directly
and requires no such access.

\section{How many rows are needed?}\label{sec:sharp}
Write $P_i,Q_j$ for the two lists of homogeneous polynomials,
$u_i,v_j$ for their outside weights, $a,b$ for the lengths of
the lists, $m$ for the number of variables, and $d>0$ for their
common degree. For a nonempty finite array $X$ of nonnegative
rows $x_s$, put $M_X(P)=\max_s P(x_s)$.

\begin{proposition}[Exact truncation loss]\label{prop:trunc}
Let $1\le k\le a$. If the comparison holds for arrays of $k$ rows,
then it holds for tensors after multiplying the right side by $a/k$.
This factor is best possible at every degree, even with $b=1$.
\end{proposition}
\begin{proof}
Start with any $a$ rows. Mark one maximizing row for each left
polynomial. Select the marks of the $k$ largest weighted contributions,
keeping multiplicities even when two marks are on the same row.
The selected array preserves at least $k/a$ of the original left
sum. The right side can only decrease. Apply the hypothesis to this
array and then Theorem~\ref{thm:scalar} to the original comparison
with the increased right side.

For sharpness take $m=a$, $P_i=x_i^d$ with weights one, and
$Q=(\sum_i x_i)^d$ with weight $k$. On $k$ rows,
\[
 \sum_i\max_s x_{si}^d\le\sum_{s=1}^k\sum_i x_{si}^d
 \le\sum_{s=1}^k\Big(\sum_i x_{si}\Big)^d\le k M_X(Q).
\]
On the $a$ unit rows the left sum is $a$ and $M_X(Q)=1$.
This proves the assertion, including failure of every smaller factor
on actual tensors by the converse of the scalar criterion.
\end{proof}

With a single polynomial on the right the optimal constant has
a particularly simple form. Assume $Q$ is nonzero and $u_i>0$.
Define $c_i=\sup\{P_i(x):Q(x)\le1,\ x\ge0\}$ with infinity allowed.
Then the least possible right weight is $\sum_i u_i c_i$.
Indeed scale the array so that $M_X(Q)=1$ when positive.
If it is zero and any left term is positive, positive rescaling
makes the corresponding $c_i$ infinite. Conversely choose one
row for each $i$ approaching its supremum. These choices are
independent because all rows have the same budget. This proves
the assertion also when a supremum is infinite or unattained.
For $Q=(\sum x_i)^d$ and $P=x^\alpha$ of degree $d$, weighted
arithmetic-geometric mean gives
\[
 c=\prod_{\alpha_i>0}(\alpha_i/d)^{\alpha_i}.
\]
Equality holds at $x=\alpha/d$. This formula supplies sharp
simultaneous bounds for arbitrary lists of monomials.

\subsection{Several budgets}
Absorb the outside weights into the \emph{scalar} polynomials,
denoting the results by $p_i,q_j$. For $z\in\mathbb R_{\ge0}^b$ set
\[
 C_i(z)=\sup\{p_i(x):x\ge0,\ q_j(x)\le z_j\ \text{for every }j\}.
\]
The feasible set always contains zero. The functions may take
infinite values. Validity is equivalent to
\begin{equation}\label{eq:budgets}
 \sum_i C_i(z)\le\sum_j z_j\quad\text{for every }z\ge0 .
\end{equation}
For sufficiency take $z_j=M_X(q_j)$. For necessity select one
feasible row per left term approximating its supremum, using an
arbitrarily large value in case of infinity. The comparison bounds
the sum by $\sum z_j$. In particular one can separate the scalar
optimizations on the left once a single vector of right budgets
has been chosen. Homogeneity lets one normalize a nonzero budget
by its sum. The zero budget is covered by monotonicity and the
limit of positive budgets tending to zero.

\begin{example}
Let $p_1=xy$, $p_2=x^2$ and $q_1=x^2$, $q_2=y^2$. Then
$C_1(z)=\sqrt{z_1z_2}$ and $C_2(z)=z_1$. The smallest factor
on the sum of right costs is the largest eigenvalue of
$\left(\begin{smallmatrix}1&1/2\\1/2&0\end{smallmatrix}\right)$,
namely $(1+\sqrt2)/2$, since a top eigenvector can be taken
positive. The substitution is $w_i=\sqrt{z_i}$. Thus even
a rational expression in tensor costs with integer multiplicities
can have a quadratic irrational as its sharp universal constant.
\end{example}

\section{The decision problem}\label{sec:complexity}
We use explicit lists of monomials with binary nonnegative integer
coefficients and exponents. Variables unused throughout can be
discarded. Unless specified otherwise, outside weights are nonnegative
rationals given in binary. All reductions in this section are
polynomial-time many-one reductions. Write $\ER$ for the class of
decision problems reducible to the truth of existential sentences
over the ordered real field with integer data. Its class of
complements is $\coER$. See \cite{SS,Compendium} for background.

\begin{theorem}\label{thm:decision}
Validity over any one field has the following complexity.
\begin{enumerate}
\item For degree one it is decidable in polynomial time.
\item For degree two and one left term it is $\mathrm{coNP}$-complete,
even with one right term.
\item For degree two and two left terms it is $\coER$-complete,
even with all weights equal to one and disjoint sets of variables
in the two left polynomials.
\item With unrestricted common degree and list lengths it is
$\coER$-complete.
\end{enumerate}
All four assertions remain true on restricting the universal
quantifier to concise symmetric binary tensors of common side.
\end{theorem}

\subsection{Membership and effective bounds}
A useful change of quantifiers removes all maxima. A violation exists
exactly when there are $a$ nonnegative rows and $b$ nonnegative
numbers $z_j$ satisfying
\begin{equation}\label{eq:exist}
 q_j(x_i)\le z_j\quad(1\le i\le a,\ 1\le j\le b),
 \qquad \sum_i p_i(x_i)>\sum_j z_j .
\end{equation}
Indeed reorder with repetition by choosing a maximizing row for
each left polynomial in a violating array and let the $z_j$ be the
old right maxima. Conversely replacing each left value by its maximum
and each $z_j$ by the right maximum preserves strict violation.
This proves the equivalence even for zero polynomials. Because all
degrees agree, the strict difference may be required to be at least
one, by scaling the rows by $c$ and the budgets by $c^d$.

For rational data, clear denominators. Repeated squaring with a new
existential variable for each multiplication yields a sentence of
polynomial length even with binary exponents. This proves the upper
bound in the last two assertions. In degree one the version with
difference at least one is a rational linear feasibility problem.
The polynomial time bound follows from the theory of linear programming
\cite{Schrijver}. As an alternative, validity in that case is
equivalent to the existence of nonnegative numbers $w_{ij}$ such that
\begin{equation}\label{eq:linearallocation}
 \sum_i w_{ij}\le1,\qquad
 p_i\le\sum_j w_{ij}q_j\quad\text{coefficientwise}.
\end{equation}
Indeed such weights give the comparison by summing the constraints.
For necessity maximize $\sum_i p_i(x_i)-\sum_j z_j$ subject to
the weak inequalities in \eqref{eq:exist} and nonnegativity.
Validity says that the maximum is zero, attained at the origin.
The dual multipliers on $q_j(x_i)-z_j\le0$ give exactly
\eqref{eq:linearallocation} by strong duality. Thus one can prove a
linear comparison by splitting each right term among the left terms.

The existential formulation works for algebraic outside weights
given by integral polynomials and rational isolating intervals.
Introduce each weight as a variable with its unique specifying
conditions. Real quantifier elimination \cite{BPR} then decides
validity. If a common multiplier $\lambda\ge0$ on the right is
unknown, the valid set is a closed upper subset of $[0,\infty)$,
as it is the intersection of closed half-lines or trivial constraints.
It is semialgebraic over the real algebraic numbers by elimination.
Thus it is either empty or has a computable algebraic least element,
including the case zero. This observation applies even if the optimal
constant is approached only at unbounded tensor dimensions.

\subsection{One quadratic on the left}
For $a=1$ there is one row. Subtracting the two scalar sides
gives the problem of deciding whether $x^\top Hx\ge0$ throughout
the orthant for a rational symmetric matrix $H$. Conversely any such
form separates by coefficient signs into two polynomials with
nonnegative coefficients, and denominators can be cleared. This
is the classical copositivity problem \cite{MK}. We give the
certificate and reduction to specify the input restrictions.

If the form is negative somewhere, minimize on the unit simplex
and take the support $I$ of a minimizer. On that face the minimizer
is interior relative to the face. Differentiation in every direction
of coordinate sum zero gives
\[
 H_{II}x_I=\lambda\mathbf 1,\quad
 \mathbf1^\top x_I=1,\quad x_I>0,\quad \lambda<0 .
\]
The sign follows on multiplication by $x_I^\top$. This rational
linear system has a solution of polynomial bit length. Indeed replace
the strict inequalities by $x_i\ge\delta$, $\lambda\le-\delta$
and maximize $0\le\delta\le1$. The feasible polytope is bounded
because $x_I$ belongs to the simplex and the equalities bound
$\lambda$. An optimal vertex has positive $\delta$ and polynomial
bit length by the determinant formula after clearing denominators.
Extension by zero supplies a certificate for failure.

For hardness take a simple graph $G$ and put
$E(x)=\sum_{ij\in E(G)}x_ix_j$, counting each edge once.
The Motzkin--Straus formula \cite{MS} is
\[
 \max_{x\ge0,\ \sum x_i=1} E(x)
   =\tfrac12(1-1/\omega(G)),
\]
where $\omega(G)$ is the largest clique size in a nonempty graph.
To see this, choose a maximizer with smallest support. If two
nonadjacent vertices occur, moving their combined mass to either
endpoint varies the objective affinely, so one choice cannot decrease
it. The support is a clique. On a clique, $2E(x)=1-\sum x_i^2$,
maximized by uniform mass. Comparing $E$ with
$(1-1/(k-1))(\sum x_i)^2/2$ gives a strict violation precisely
for graphs containing a clique of size at least $k\ge2$. This
reduces the classical clique problem \cite{Karp} to failure with
one polynomial on each side.

\subsection{A strict quadratic feasibility problem}
We need an open feasibility problem with a controlled syntax.
The following reduction explains why strict inequalities suffice
despite the use of exact multiplication in the definition of $\ER$.

\begin{lemma}\label{lem:strict}
It is $\ER$-complete to decide whether some $x\ge0$ satisfies
\[
 P_j(x)<Q_j(x)\qquad (1\le j\le h)
\]
for homogeneous quadratics with nonnegative integer coefficients.
\end{lemma}
\begin{proof}
Membership is immediate. We use Schaefer and \v Stefankovi\v c
\cite[Lemma 2.8 in the preprint]{SS}, which gives $\ER$-hardness
of strict positivity somewhere on real space for a single polynomial
of degree at most six. Write each real variable as the difference
of two nonnegative ones, expand, and separate positive from negative
coefficients. This produces a test $U>V$ for two nonnegative
polynomials on the orthant. The expansion is polynomial in length
because the degree is bounded. Add one to both sides. Construct
two monotone arithmetic circuits for the results using addition,
multiplication, nonnegative input variables and positive constants.
Avoid zero constants by omitting zero terms. One may assume the
inputs are strictly positive by continuity.

For the circuit of $U+1$ take a separate positive variable at
each gate, required to be strictly less than the result of that gate
on its incoming variables. For the circuit of $V+1$ require it to
be strictly greater. Include output copy gates if necessary. Demand
that the first output variable exceed the second. By monotonicity
this implies the original comparison. Conversely at any fixed
positive input satisfying the comparison, compute the first circuit
with a factor $1-\epsilon$ applied after each gate, and the second
with a factor $1+\epsilon$. For $0<\epsilon<1$ all approximants
are positive. Continuity at $\epsilon=0$ preserves the output
comparison for small $\epsilon$. This proves strict feasibility
with polynomials of degree at most two.
Finally homogenize each inequality to degree two with the same
variable $z$, imposing $0<z^2$. At any solution divide every
other variable by $z$ to recover the original test. Move terms
of negative sign to the opposite side and clear denominators.
\end{proof}

\subsection{Two rows encode simultaneous comparisons}
The main point of the lower bound is to make one strict scalar
violation enforce all the inequalities of Lemma~\ref{lem:strict}.
We first show how two independent inputs can be compared in
absolute value using only ranks of positive polynomials.

Let $A_\nu(X)$ and $B_\nu(Y)$ be paired lists of homogeneous
quadratics in two disjoint groups of variables. Let $t$ be one
of the $X$ variables. Consider the rank comparison
\begin{equation}\label{eq:absdiff}
 \begin{aligned}
 &\Rk\Big(t^2+\sum_\nu A_\nu(X)\Big)
       +\Rk\Big(\sum_\nu B_\nu(Y)\Big)\\
 &\hspace{24mm}\le
       2\sum_\nu\Rk\big(A_\nu(X)+B_\nu(Y)\big).
 \end{aligned}
\end{equation}
Inside the ranks, the symbols have the tensor interpretation,
including $t^2=t\boxtimes t$.

\begin{lemma}\label{lem:abs}
Comparison \eqref{eq:absdiff} fails if and only if there are
nonnegative scalar assignments $X,Y$ with
\begin{equation}\label{eq:residual}
 t^2>\sum_\nu |A_\nu(X)-B_\nu(Y)|.
\end{equation}
\end{lemma}
\begin{proof}
Use the scalar criterion. In a violating array retain the $X$
coordinates of a row maximizing the first left polynomial and
the $Y$ coordinates of one maximizing the second. Use them on
separate rows $(X,0)$ and $(0,Y)$ even if the original maximizers
were the same row. The left values stay fixed by homogeneity and
disjointness. Each new right maximum is
$\max(A_\nu(X),B_\nu(Y))$, no larger than its original value by
nonnegativity. Now $2\max(a,b)-a-b=|a-b|$ gives the claim in both
directions.
\end{proof}

Given the strict system of Lemma~\ref{lem:strict} in $n$ variables,
take $X=(x,t,s_1,\ldots,s_h)$ and $Y=y$ with $n$ coordinates in
each of $x,y$. Let $M$ be the maximum of one and the coefficients
of the $Q_j$ after collecting monomials. Use the following pairs.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Index & $A_\nu(X)$ & $B_\nu(Y)$\\
\midrule
$j=1,\ldots,h$ & $P_j(x)+2t^2+s_j^2$ & $Q_j(y)$\\
$1\le i\le l\le n$ & $M x_ix_l$ & $M y_iy_l$\\
\bottomrule
\end{tabular}
\end{center}
If the strict system has a solution, set $y=x$ and choose $t>0$
so small that $2t^2$ is less than every gap. Fill each remaining
gap with $s_j^2$. The discrepancy sum is zero, giving a violation.

Conversely let $D$ be the sum in \eqref{eq:residual} and split it
into $D_1+D_2$ according to the two lines of the table. Each
$|Q_j(y)-Q_j(x)|$ is bounded by $D_2$ by expansion in monomials.
Each discrepancy on the first line is at most $D_1$. Therefore
\[
 Q_j(x)-P_j(x)\ge 2t^2+s_j^2-D_1-D_2>t^2>0 .
\]
This recovers a strict solution without assuming that the two rows
agree exactly. The number of pairs is polynomial and the coefficient
bit lengths are polynomial. The outside factor two may be implemented
by repeating each right term. This completes the proof of
Theorem~\ref{thm:decision}, since the restricted witnesses are supplied
by Theorem~\ref{thm:scalar}.

\subsection{Why a strict gap suffices}
The reduction has two approximation steps that serve different
purposes. First, a true scalar instance permits a positive value of
$t$, however small. All equalities between duplicated monomials in
the forward construction are exact. Second, the tensor realization
only needs to preserve a positive difference of the two sides.
A fixed tolerance independent of the input would be unjustified.
On the reverse path the entire absolute error is charged to the
same $t^2$ and never needs comparison to a machine precision.

For a concrete instance take $P_1=x_1^2$, $Q_1=2x_1x_2$,
$P_2=x_2^2$, $Q_2=2x_1x_2$. At $x=y=(1,1)$ take $t=1/2$ and
$s_1=s_2=1/\sqrt2$. Both first-line values are two on each
side and all three matching values are two as well. The two left
maxima sum to $20+1/4$, against a right sum of $20$. In contrast
if the two coefficients of $x_1x_2$ are reduced to one, the two
strict conditions demand simultaneously $x_1<x_2$ and $x_2<x_1$
with positive coordinates. The resulting rank comparison holds in
all dimensions. The example exhibits how the many right terms
encode simultaneous requirements while the left list has length
two throughout.

\section{A doubly exponential lower bound on witness dimensions}
\label{sec:dimensions}

A finite row test and a finite search through tensor formats have
quite different costs. Even when the array has only
linearly many scalar entries, the range of
scales inside one row can be enormous. The next construction forces
that range in every violating tuple.

\begin{theorem}\label{thm:huge}
For each $n\ge1$ there is a false universal comparison of degree two
with two left terms, $O(n)$ variables and $O(n)$ monomial occurrences
in total, with bounded integer coefficients and unit outside weights,
having the following properties over every field.
\begin{enumerate}
\item In every tensor violation a designated input $Z$ has
$\Rk(Z)>2^{2^n}$. In particular some dimension of $Z$ exceeds
$2^{2^{n-1}}$.
\item If all inputs are concise of common side $N$, then
$N>2^{2^n}$. There exist violating tuples with these restrictions
and with symmetric zero-one entries.
\item Every violating scalar array has a row containing two positive
entries whose ratio exceeds $2^{2^n}$. Rational arrays exist, but
in ordinary binary numerator and denominator notation their total
bit length is at least $2^n$.
\end{enumerate}
Here $n$ denotes the number of squaring steps. The sparse encoding
with binary variable indices takes $O(n\log(n+2))$ bits.
\end{theorem}

\begin{proof}
Use homogeneous strict inequalities in nonnegative variables
$z,x_0,\ldots,x_n$ as follows.
\begin{equation}\label{eq:chain}
 2x_0z<z^2,\qquad x_{i+1}z<x_i^2\quad(0\le i<n),
 \qquad 0<x_n z.
\end{equation}
These are feasible with $z=1$, $x_0=1/4$ and
$x_{i+1}=x_i^2/2$. In every solution $z>0$ and
\[
 0<\frac{x_n}{z}<\left(\frac{x_0}{z}\right)^{2^n}
                         <2^{-2^n}.
\]
Apply the construction of \eqref{eq:absdiff} with these left
and right quadratics as $P_j,Q_j$. In its second group of pairs
use only the monomials appearing in some $Q_j$, each once. They
are $z^2,x_0^2,\ldots,x_{n-1}^2,x_nz$. The proof of the bound
$|Q_j(y)-Q_j(x)|\le D_2$ is unchanged, and $M=1$ suffices.
There are $n+2$ inequalities, $n+2$ distinct matching monomials,
and one squared slack per inequality.

There is one detail about coefficient size. In the single polynomial
$\sum A_\nu+t^2$, the repeated margin $2t^2$ would give an
unbounded coefficient. To keep the coefficients bounded, replace
the margin in the $j$th inequality by $2t_j^2$ using fresh variables
$t_1,\ldots,t_{n+2}$, and retain the reward $t^2$ with $t=t_1$.
We must enforce comparable margins without adding a large
coefficient elsewhere. For each $1\le j<n+2$ use a fresh variable
$w_j$ in the second group and append the two pairs
\[
 (2t_j^2,2w_j^2),\qquad (2t_{j+1}^2,2w_j^2).
\]
The proof of Lemma~\ref{lem:abs} still applies. Let $D_3$ be
the sum of absolute discrepancies of these added pairs. By the
triangle inequality along the chain,
\[
 2|t_j^2-t_1^2|\le D_3
 \quad\text{for every }j .
\]
Thus in a violation
\[
 Q_j(x)-P_j(x)\ge 2t_1^2+s_j^2-D_1-D_2-D_3>t_1^2>0.
\]
Conversely set all margins and all $w_j$ equal to the same small
positive $t_1$ and fill the slacks as before. The modified comparison
is false by Theorem~\ref{thm:scalar}. Every margin variable appears
in at most two added pairs and one original discrepancy, and only
one receives a reward. The original monomials occur with bounded
multiplicity in each left polynomial as well. Repeating right terms
removes the outside factor two. This proves the asserted size bounds.

For any violating scalar array, take a row maximizing the first
left polynomial. Retain its entire first group in the proof of
Lemma~\ref{lem:abs}. The preceding estimates prove \eqref{eq:chain}
on this very row. If $z=a/b$ and $x_n=c/d$ are positive rationals
then $ad>2^{2^n}bc\ge2^{2^n}$, proving the bit bound. Strict
scalar feasibility also gives rational arrays by density.

Now suppose actual tensors violate the comparison. Take a spectral
point $F$ maximizing the first left polynomial and another maximizing
the second. As in the proof of Theorem~\ref{thm:scalar}, the two
evaluation rows violate the scalar inequality. In particular the
first row gives $F(Z)>2^{2^n}F(X_n)$, where $X_n$ is the input
corresponding to $x_n$. Positivity forces $X_n\ne0$, hence
$F(X_n)\ge1$. This proves the rank assertion. Every three-tensor
of dimensions bounded by $D$ has ordinary rank at most $D^2$,
by expanding in bases of the first two legs, proving the first
dimension bound.

For the common-side conclusion retain more information from the
original tensor comparison. Put $a_\nu=A_\nu(F(T))$ and let
$b_\nu$ denote $B_\nu$ evaluated at the second maximizing point.
Write $R_\nu=\Rk(A_\nu(T)\oplus B_\nu(T))$, using $T$ for the
entire tuple with the two variable groups understood. Then
\[
 \sum_\nu(2R_\nu-a_\nu-b_\nu)<t_1^2,\qquad
 R_\nu\ge\max(a_\nu,b_\nu).
\]
All terms in parentheses are nonnegative and each dominates
$R_\nu-a_\nu$. Consider the matching pair for $x_n z$.
Its value $a_\nu=x_n z$ is strictly larger than $t_1^2$ by
the last recovered inequality with its margin. Thus
$R_\nu<a_\nu+t_1^2<2x_nz$. On the other hand a flattening
point evaluates both product summands at $N^2$ by conciseness,
so $R_\nu\ge2N^2$. We have proved
\[
 N^2<x_n z<2^{-2^n}z^2\le 2^{-2^n}N^{4/\sqrt3}.
\]
The last inequality is the cubic-format upper bound of
\cite[Theorem~1.1]{BRect}. Since $0<4/\sqrt3-2<1$ this proves
the claimed strict bound and in fact gives
$\log_2 N>2^n/(4/\sqrt3-2)$. The existence with all the stated
restrictions follows from Theorem~\ref{thm:scalar}.
\end{proof}

This last step uses two different spectral points for different
purposes. The point maximizing the first polynomial recovers a
long chain of scalar inequalities. The flattening point supplies
a floor for one \emph{right rank}. Conciseness would not by itself
justify replacing the value of every spectral point by that floor.

\begin{corollary}[Size of the normalized violation]
Normalize a violating scalar array in Theorem~\ref{thm:huge} so that
its largest entry is one. The difference between the two sides is
strictly smaller than $2^{-2^n}$.
\end{corollary}
\begin{proof}
Before discarding any coordinates, the excess is at most the reward
$t_1^2$ at the first maximizing row. The last inequality and
\eqref{eq:chain} give $t_1^2<x_n z<2^{-2^n}z^2\le 2^{-2^n}$.
\end{proof}

Consequently testing at a fixed numerical tolerance can miss a
failure even with two rows and bounded coefficients. The small
margin and the large tensor dimension arise from the same scalar
system. Neither estimate requires a lower bound on the rate of
convergence in the rectangular rank theorem.

\section{Actual spectral images and radial segments}

An additional theorem about the ordinary spectrum recovers the
segments themselves. For complex tensors, Vrana and Zuiddam \cite{BVZ} proved path-connectedness of the spectrum. Zhou \cite[Corollary~4.8]{BZhou} proves
path-connectedness for arbitrary fields in the topology of pointwise
convergence. A stronger contraction to a flattening point is given
by Winters \cite[Theorem~1]{BWinters}. We use only that evaluation
at a fixed tensor has the intermediate value property between any
two spectral points. The rectangular input alone already suffices
for the downward-closure results of the preceding sections.

\begin{theorem}\label{thm:segmentsblocks}
Suppose $V_1,\ldots,V_p$ are nonzero and some spectral point $F_0$
satisfies $\max_s h_{V_s}(F_0)\le b$. Write $\mathcal H=\{(h_{V_s}(F))_s:F\in\Delta\}$ for the normalized image. With $\gamma$ as in
Corollary~\ref{cor:axesblocks}, the Hausdorff distance for the maximum
norm satisfies
\[
 d_{\rm H}\left(\mathcal H,\ \bigcup_{s=1}^p [0,e_s]\right)
 \le \max\{b,\sqrt\gamma\}.
\]
In particular, for the arrays of Theorem~\ref{thm:blocks}, this
distance is at most $n^{-\delta/2+o(1)}$ in each fixed field.
\end{theorem}

\begin{proof}
The inclusion of $\mathcal H$ in the $\sqrt\gamma$ neighborhood
follows from Corollary~\ref{cor:axesblocks}. Put
$r=\max\{b,\sqrt\gamma\}$ and consider $t e_s$ with $0\le t\le1$.
If $t\le r$, the vector at $F_0$ lies within distance $r$. Otherwise
choose a path from $F_0$ to a point maximizing $V_s$. Along it
$h_{V_s}$ takes the value $t$. At such a point every other
coordinate is at most $\gamma/t\le r$, as required.

For the arrays use the first flattening rank as $F_0$. It is
spectral because flattening respects direct sums and grouped products
up to changes of bases, and restriction cannot increase matrix rank.
By conciseness, $b=\max_s N/\Rk(B_s)=n^{\beta-1+o(1)}$ works.
Now $\delta\le 1-\beta$ and
$\gamma\le n^{-\delta+o(1)}$.
\end{proof}

For a concrete distinction between the two kinds of convergence,
take two blocks and evaluate $f(x,y)=x(1-x)+y(1-y)$.
The maximum of $f$ on the normalized image tends to $1/4$,
although $f$ vanishes at both unit vectors and at zero.
The upper estimate follows by continuity on the cube and the
lower estimate requires approaching an interior point of a
segment. On the other hand the maximum of $xy$ tends to zero,
even though each coordinate alone attains one.

The same geometry describes sums of blocks with different
multiplicities. We state this consequence to specify precisely
what happens to nonmonotone objectives. For a nonnegative real
$p$ by $m$ array $X$ write $x_s$ for its rows and
\[
 \mathcal S(X)=\bigcup_{s=1}^p\{t x_s:0\le t\le1\}.
\]
Set $M=\max_{s,i}x_{si}$. Given a positive number $L$, choose any
nonnegative integers $k_{si}$ satisfying
\[
 \left|\frac{k_{si}\Rk(V_s)}{L}-x_{si}\right|\le e,
 \qquad C_i=\bigoplus_s V_s^{\oplus k_{si}}.
\]
One may always take the floors of $L x_{si}/\Rk(V_s)$ and use
$e=\max_s\Rk(V_s)/L$. For each $F$ we have the exact matrix
identity
\[
 (F(C_i)/L)_{i=1}^m=(h_{V_s}(F))_{s=1}^p
             \left(\frac{k_{si}\Rk(V_s)}{L}\right)_{s,i}.
\]
Replacing the last matrix by $X$ incurs error at most $pe$ in
maximum norm. Multiplication by $X$ has Lipschitz constant at
most $pM$ in that norm and maps the coordinate segments onto
$\mathcal S(X)$. Hence
\begin{equation}\label{eq:starsblocks}
 d_{\rm H}\left(\{(F(C_i)/L)_i:F\in\Delta\},\mathcal S(X)\right)
 \le pe+pM\max\{b,\sqrt\gamma\}.
\end{equation}
Here $\Delta$ denotes the ordinary asymptotic spectrum.
Thus every continuous function on the orthant, with no
monotonicity hypothesis, has both its maximum and its minimum
converge to the corresponding extrema on $\mathcal S(X)$ whenever
the displayed error tends to zero for fixed $X$. This follows
from uniform continuity on a common compact box. The conclusion
persists under changes of all the normalized evaluations by a
uniform $o(1)$, by the triangle inequality for Hausdorff distance.

\subsection{Realizing compact sets star-shaped about the origin}

For a tuple $T=(T_1,\ldots,T_m)$ and common positive normalization $L$
write
\[
 \mathcal I(T,L)=\{(F(T_1),\ldots,F(T_m))/L:F\in\Delta\}.
\]
This is the actual compact image in the nonnegative orthant.
We call $K$ star-shaped about zero when $t x\in K$ for all
$x\in K$ and $0\le t\le1$.

\begin{theorem}\label{thm:compactstars}
Fix a field and let $K\subset\mathbb R_{\ge0}^m$ be nonempty,
compact and star-shaped about zero. Fix $1<\kappa\le2/\sqrt3$.
There are common sides $N_j\to\infty$, positive numbers $L_j$
and tuples $T^{(j)}$ of symmetric concise zero-one tensors of side
$N_j$ such that
\[
 d_{\rm H}\bigl(\mathcal I(T^{(j)},L_j),K\bigr)\longrightarrow0,
 \quad
 \frac{\log L_j}{\log N_j}\longrightarrow\kappa,\quad
 \frac{\log\Rk(T_i^{(j)})}{\log N_j}\longrightarrow\kappa
 \quad(1\le i\le m).
\]
In particular an identically vanishing coordinate of the target
is allowed. All three conclusions persist under changes to the
tensors of ordinary rank $O(N_j)$, except for the structural
requirements of symmetry, conciseness and zero-one entries.
\end{theorem}

\begin{proof}
First fix a finite list $X$ of rows with positive maximum in
each column. In the construction of Theorem~\ref{thm:rows}
we have $e=o(1)$, $b=o(1)$ using a flattening and $\gamma=o(1)$.
By \eqref{eq:starsblocks} the actual images tend to $\mathcal S(X)$.
The extra scalar units to equalize sides change each normalized
evaluation by $o(1)$. For each fixed $\sqrt3/2<\beta<1$ this
realizes the finite union with both kinds of logarithmic ratios
tending to $1/\beta$.

For each positive integer $j$ choose a finite $1/j$-net in $K$
with centers in $K$. Adjoin the single row $(1/j,\ldots,1/j)$,
obtaining a matrix $X_j$. The added row enforces the positive
column condition. Every segment from zero to a net point remains
in $K$, and the entire added segment lies within $1/j$ of zero
in the maximum norm. Since zero belongs to $K$, this gives
\[
 d_{\rm H}(\mathcal S(X_j),K)\le 1/j.
\]
Choose $\beta_j\in(\sqrt3/2,1)$ with $1/\beta_j\to\kappa$.
For fixed $j$, apply the finite construction at $\beta_j$ and
choose a size so large that the Hausdorff error relative to
$\mathcal S(X_j)$ and the absolute differences of all logarithmic
ratios from $1/\beta_j$ are below $1/j$. Increase the size if
needed to have $N_j>N_{j-1}$ for $j>1$. This diagonal choice
proves the limits even when the net cardinalities grow rapidly.

Finally $N_j/L_j$ and $N_j/\Rk(T_i^{(j)})$ tend to zero since
$\kappa>1$. An ordinary-rank change of order $N_j$ moves each
spectral value and each asymptotic rank by $O(N_j)$ as in
Proposition~\ref{prop:stableblocks}. The normalized images and the
logarithmic ratios therefore have the same limits.
\end{proof}

For instance, take the nonconvex compact target
$K=\{(x,y)\in[0,1]^2:xy\le1/8\}$. It is star-shaped about zero.
On this set the two coordinate maxima are one, whereas
the maximum of the product is $1/8$ and the maximum of the sum
is $9/8$. Indeed if $x\le1/8$, then $x+y\le9/8$. Otherwise use
$y\le1/(8x)$ and maximize the convex function $x+1/(8x)$ on
$[1/8,1]$ at an endpoint. These three maxima can therefore be
approached together with the full image and with both tensors
having limiting exponent $2/\sqrt3$.

\subsection{Testing functions that need not increase in the coordinates}

For a continuous $f\colon\mathbb R_{\ge0}^m\to\mathbb R_{\ge0}$ put
\[
 \mathcal M_f(T)=\max_{F\in\Delta} f(F(T_1),\ldots,F(T_m)).
\]
When $f$ is a polynomial with nonnegative integer coefficients,
this is the asymptotic rank of the corresponding tensor polynomial.
The definition also compares functions which decrease in some
directions. For example $f(x,y)=|x-y|$ measures the largest
discrepancy of the two evaluations at a common point. One cannot
compute it in general from the two separate ranks.

\begin{theorem}\label{thm:nonmonotonestars}
Let $f_1,\ldots,f_a,g_1,\ldots,g_b$ be nonnegative continuous
functions on the nonnegative orthant, positively homogeneous of
a common real degree $d>0$. Suppose $a,b\ge1$ and the weights
$u_i,v_j$ are nonnegative. Over each field the following are
equivalent.
\begin{enumerate}
\item For every tuple $T$ one has
$\sum_i u_i\mathcal M_{f_i}(T)\le\sum_j v_j\mathcal M_{g_j}(T)$.
\item The same holds for all tuples of symmetric concise zero-one
tensors of a common side.
\item For every list of $a$ nonnegative rows,
\[
 \sum_i u_i\max_{s\le a} f_i(x_s)
 \le\sum_j v_j\max_{s\le a}g_j(x_s).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
The first assertion implies the second. Suppose the second holds.
Use the compact target $\mathcal S(X)$ for the prescribed list of
rows and the sequence in Theorem~\ref{thm:compactstars}. Write $\ell$ for the sequence index and divide
the inequality by $L_\ell^d$. Each normalized
maximum converges to the maximum on $\mathcal S(X)$ by continuity
on a fixed compact box. For each of our functions $f$,
\[
 \max_{x\in\mathcal S(X)} f(x)
 =\max_{s,\ 0\le t\le1} t^d f(x_s)=\max_s f(x_s).
\]
Here nonnegativity is essential to keeping the endpoint maximum.
This proves the third assertion. Finally take one maximizing point
for each $f_i$ on a given tuple. The corresponding $a$ evaluation
rows realize the entire left side, and each right maximum over these
rows is bounded by the unrestricted maximum. Thus the third assertion
implies the first.
\end{proof}

In fact this last test needs no connectivity theorem. In the proof
for a finite target, the upper inclusion of the normalized images
in shrinking neighborhoods of the segments and the approximation
of the endpoints already suffice. Both follow from
Corollary~\ref{cor:axesblocks} and the linear map used in
\eqref{eq:starsblocks}. Connectivity gives the stronger assertion
about arbitrary continuous objectives, including those attaining
their extrema strictly inside a segment.

Taking $f=\max\{P,0\}$ or $f=|P|$ for a signed real homogeneous
polynomial $P$ gives examples with genuine cancellation inside
the scalar evaluation. For algebraic coefficients and weights,
these functions have graphs definable over the real algebraic
numbers, so the same real closed field test applies. The interpretation
is a maximum of a signed expression after taking its positive part
or absolute value. It entails no subtraction in the tensor semiring.

\section{Prescribing the deepest Hessian scheme at linear cost}
\label{sec:g-complete}

Can one detect every false inequality on smooth hypersurfaces with a
specified degeneracy locus? There are two distinct difficulties. An
arbitrary array has no reason to arise from a cubic with the required
geometry. Even a deformation that produces the right geometry may
destroy the inequalities we wish to detect. The construction below
bounds the ordinary tensor rank of the entire alteration. This controls
all spectral points with a single estimate.

Throughout this section and the geometric applications, $\kk$ is a
field of characteristic zero. Write $\mathbb P(V)$ for the space of
lines in $V$. A cubic $f$ has a unique symmetric polarization $T_f$
with $T_f(u,u,u)=f(u)$. Thus
\[
 df_u=3T_f(u,u,-),\qquad H_f(u)=6T_f(u,-,-),
\]
where $H_f$ denotes the Hessian matrix. We write $D_j(f)$ for the
closed subscheme of $\mathbb P(V)$ defined by all $(j+1)$-minors of
$H_f$. Its ambient space is the whole projective space. When $D_j(f)$
is nonempty and $D_{j-1}(f)$ is empty, we call $D_j(f)$ the minimum
Hessian rank scheme. These assertions concern geometric points, so a
minimum scheme can have no rational point. Rationality of a hypersurface
will mean birationality over $\kk$ to projective space.

Hessian loci of smooth cubics have strong dimension constraints.
See Bricalli, Favale and Pirola \cite{GBFP} on the geometry of the
general cubic and Bricalli \cite{GB} on linear spaces in Hessian loci.
In particular the bound $\dim D_j(f)\le j-1$ for a smooth cubic
leaves room to prescribe a scheme if one can raise $j$ along with
the complexity of its presentation. Our construction fixes such a
presentation while the number of variables tends to infinity. The
threshold can then be fixed or can grow linearly in the number of
variables.

\subsection{The presentation and the completion statement}

\begin{lemma}\label{lem:g-present}
For each nonempty projective scheme $X$ over $\kk$ there are a space
$A$ of dimension $d\ge 1$ and an injective linear map $L$ from $A$
to the symmetric $t$ by $t$ matrices such that
\[
 X\simeq V(I_2(L))\subseteq\mathbb P(A).
\]
Here $I_i$ denotes the ideal of $i$-minors. Every geometric point of
this scheme has matrix rank one.
\end{lemma}

\begin{proof}
Choose any projective embedding and use a Veronese map of degree
$D\ge 1$ at least as large as the degrees of homogeneous ideal
generators. The Veronese coordinate ring has generators indexed by
monomials of degree $D$, with relations generated by quadratic
exchanges. To see this, partition a multiset of letters into blocks
of size $D$. Successive exchanges between two blocks put the first
block into any prescribed configuration. Induct on the remaining
blocks. Grouping the terms of a polynomial relation by their image
monomial then expresses it in the exchange ideal.

If $g$ is an ideal generator of degree $e\le D$, each monomial
multiple of $g$ of degree $jD$ with $j\ge 1$ factors as a degree
$D$ multiple times a monomial of degree $(j-1)D$. Consequently the
extra relations for $X$ in the Veronese ring are generated in its
first degree. Eliminating all linear equations gives a presentation
by quadrics in coordinates $u_1,\ldots,u_t$. The use of the graded
ideal here preserves nilpotents.

Replace $u_i u_j$ by the entry $Y_{ij}=Y_{ji}$ of a symmetric
matrix and take $A$ to be the solution space of the resulting linear
equations, with $L$ its inclusion. It has positive dimension because
$X$ has a geometric point. On $Y_{ii}=1$ the minors of size two give
exactly
\[
 Y_{jk}=Y_{ji}Y_{ik}.
\]
The equations of $A$ become the original quadrics in the chart
$u_i=1$. These isomorphisms glue by the quadratic Veronese map and
the charts cover by $Y_{ij}^2=Y_{ii}Y_{jj}$. Injectivity excludes
rank zero in projective space.
\end{proof}

Fix $A,L,d,t$ from this lemma. Let $h$ be large and take
\[
 V=A\oplus E\oplus B,\qquad \dim E=h-d,\quad \dim B=h.
\]
Choose $W_0\subset B$ of dimension $w=\lfloor h/3\rfloor$.
A mixed cubic in $e\in E$ and $b\in B$ is a sum of components of
bidegrees $(2,1)$ and $(1,2)$. Independence of $W_0$ means that it
factors through $E\oplus(B/W_0)$.

\begin{theorem}[Completion with bounded ordinary rank cost]
\label{thm:g-complete}
For all sufficiently large $h$, every integer $k$ satisfying
\[
 1\le k\le h/(20(t+1))
\]
and every mixed cubic $H_0$ independent of $W_0$ admit a cubic $f$
on $V$ with the following properties. Set $r=4d+k$ and $s=4d+2k$.
\begin{enumerate}
\item The hypersurface $Y=V(f)$ is smooth and rational over $\kk$
and contains $\mathbb P(A\oplus E)$ and $\mathbb P(B)$.
\item $D_r(f)$ equals the given copy of $X$ on $\mathbb P(A)$ as
a scheme. The Hessian has rank $r$ on its geometric points and rank
at least $s$ at every other geometric point of $\mathbb P(V)$.
\item Extending $H_0$ by the projection from $V$, one has
\[
             \rk(T_f-T_{H_0})\le C_L h
\]
with $C_L$ independent of $h,k$ and $H_0$.
\end{enumerate}
\end{theorem}

For example, take $k=\lfloor h/(20(t+1))\rfloor$. The ratio $s/r$
tends to two, and $r/(2h)$ tends to a strictly positive constant.
Both limits will persist for the witnesses to false inequalities.
The numerical allowance for $k$ leaves slack for the construction.

\subsection{The fixed part of the equation}

Use coordinates $a,e,b$ on the respective spaces and decompose the
coordinates of $B$ into lists
\[
 b=(z,x,y,v,u),\qquad
 (|z|,|x|,|y|,|v|)=\left(\binom{d+1}{2},d,2d-1,kt\right).
\]
The remaining coordinates $u$ can be chosen to include $W_0$ since
$kt\le h/20$ and the other lengths are fixed. Denote the list of
quadratic monomials on $A$ by $a^{[2]}$. Identify $a$ and $x$ with
univariate polynomials of degree less than $d$ in fixed bases. Write
$P(a)x$ for the coefficient column of their product. Multiplication
by each nonzero polynomial is injective over every extension of
$\kk$. In particular $P(a)$ has rank $d$ when $a\ne 0$, and the
analogous map in $a$ has rank $d$ when $x\ne 0$.

Consider the equation
\begin{equation}\label{eq:g-f}
 f=\langle z,a^{[2]}\rangle+y^{\mathsf T}P(a)x+
        \tfrac12 v^{\mathsf T} L(a)^{\oplus k} v+H(e,b)
\end{equation}
for a mixed cubic $H$ to be chosen. At $(a,0,0)$, $a\ne 0$, the
first term contributes to the Hessian a pair of transposed blocks
between $A$ and the $z$ coordinates. Each has rank $d$, since
the derivative of $a\mapsto a^{[2]}$ at $a$ is injective. Indeed,
if $a_i\ne 0$, differentiating $a_i^2$ detects the $i$th entry of
a tangent vector and then differentiating $a_i a_j$ detects every
other entry. The next term gives the two blocks $P(a),P(a)^{\mathsf T}$
between $x$ and $y$. The remaining nonzero block is $L(a)^{\oplus k}$,
as the second derivatives of $H$ vanish there. Thus
\begin{equation}\label{eq:g-plane}
 \operatorname{rank} H_f(a,0,0)=4d+k\operatorname{rank}L(a).
\end{equation}
Moreover the $z$ derivative of $f$ is $a^{[2]}$ on $e=0$. This
keeps the entire prescribed plane in the smooth locus.

The three fixed summands have polarized rank bounded by a constant
depending on the presentation times $1+k$. In fact the first two
use fixed lists of monomials and the third is a sum of $k$ copies of
a fixed form, possibly sharing variables. Each monomial has
polarization of rank at most six. To maintain the required estimate,
we shall use only $O(h)$ further monomials in varying linear forms.

\subsection{Choosing the linear forms}

Put $p=h-d$ and $q=8h$. Select $q$ pairs
$(\ell_i,m_i)\in E^*\times B^*$, and consider
\begin{equation}\label{eq:g-H}
 H=H_0+\sum_{i=1}^q
 \bigl(c_i\ell_i(e)^2m_i(b)+d_i\ell_i(e)m_i(b)^2\bigr).
\end{equation}
Each displayed pair costs at most six simple tensors after polarization.
We separate the choice of the forms from that of the scalars. All
dimension computations can be made over an algebraic closure. The
incidences use equations and open conditions defined over $\kk$.
Whenever a bad incidence has dimension smaller than the affine
parameter space, the closure of its image is proper. Finitely many
such exclusions and nonempty open conditions can be imposed together
by irreducibility. The resulting open has a $\kk$-point by infinitude
of the field.

\begin{lemma}\label{lem:g-der}
For general pairs of forms, at every geometric $(e,b)\ne(0,0)$ the
linear part of the map from the $2q$ scalars to $(d_E H,d_B H)$
has image
\[
 \begin{cases}
 E^*\oplus B^* & e\ne 0,\ b\ne 0,\\
 0\oplus B^* & e\ne 0,\ b=0,\\
 E^*\oplus 0 & e=0,\ b\ne 0.
 \end{cases}
\]
\end{lemma}

\begin{proof}
First allow all mixed cubics. With both vectors nonzero take bases
in which the given vectors are first basis vectors. The two radial
derivatives of $e_1^2 b_1,e_1 b_1^2$ give the matrix
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$
of determinant three. The monomials $e_i b_1^2$ and $e_1^2 b_j$
for $i,j>1$ independently supply the transverse derivatives.
On either axis only the indicated derivatives survive, and all of
them are attained by multiplying a square evaluating to one by an
arbitrary linear form on the other space.

The two kinds of products in \eqref{eq:g-H}, as the forms vary, span
all mixed cubics by polarization of quadratics. Fix a point in a
stratum and a nonzero functional on the indicated image space. Its
annihilating the derivatives of both products for a single pair
defines a proper closed subset of that pair's parameter space.
Independence of the $q$ choices gives codimension at least $q$.
The point and the functional can both be projectivized and together
have dimension at most $2(p+h-1)<q$. Projection on each of the
three strata proves the assertion.
\end{proof}

The second condition keeps low ranks away from the plane. Write
$n_i=m_i|_{W_0}$ and regard $\ell_i\otimes n_i$ as a $p$ by $w$
matrix. For a scalar vector $\tau$ write $\operatorname{supp}\tau$
for its nonzero coordinates.

\begin{lemma}\label{lem:g-sparse}
For general choices of the pairs and every coefficient vector $\tau$ of length $q$
over any extension field,
\[
 \operatorname{rank}\left(\sum_i\tau_i\ell_i\otimes n_i\right)
 \le s\quad\Longrightarrow\quad
 |\operatorname{supp}\tau|\le s .
\]
One may require simultaneously that every $p$ of the $\ell_i$ and
every $h$ of the $m_i$ be independent.
\end{lemma}

\begin{proof}
The restrictions $n_i$ are free parameters since the restriction map
is surjective. We may require independence of every $w$ of them,
as well as the two stated independence conditions. Each determinant
is a nonzero polynomial in the original parameter space. For support
of size $j\le p$, the matrix factors as the product of a full column
rank matrix, an invertible diagonal matrix and a matrix of rank
$\min(j,w)$. This suffices since $w>s$ for large $h$.

Fix the left columns satisfying the independence condition.
For any fixed projective $\tau$ of support larger than $p$,
the linear map from the $q$ right columns to the matrix sum is
surjective. Indeed a basis among the active left columns already
suffices. The locus of matrices of rank at most $s$ has codimension
$(p-s)(w-s)$, as follows by choosing an invertible pivot of size $j$
on each rank $j$ stratum. The two strips and pivot give
$j(p+w-j)$ parameters and determine the remaining entries. See also
\cite{GBV} for the general determinantal framework. For all allowed
$k$ and sufficiently large $h$,
\[
 (p-s)(w-s)>q-1,
\]
since $s\le 4d+h/10$. Thus the incidence over these projective
coefficient vectors still has positive codimension after projection.
The bound is uniform over the open of left columns used above.
\end{proof}

\subsection{Uniform exclusion and smoothness}

Fix forms satisfying both lemmas. The $E$ by $W_0$ block of the
Hessian of $f$ is
\begin{equation}\label{eq:g-psi}
 \Psi(e,b)=\sum_{i=1}^{q}2\bigl(c_i\ell_i(e)+d_i m_i(b)\bigr)
                  \ell_i\otimes n_i .
\end{equation}
The independence of $H_0$ from $W_0$ is used exactly here. The fixed
part of \eqref{eq:g-f} has no $E$ variable. The displayed matrix is
therefore linear in $(e,b)$, independent of $a$ and independent of
the prescribed tensor.

\begin{lemma}\label{lem:g-exclusion}
For general scalar coefficients in \eqref{eq:g-H},
$\operatorname{rank}\Psi(e,b)>s$ for all nonzero geometric $(e,b)$.
In particular $\Psi$ is injective as a linear map.
\end{lemma}

\begin{proof}
Fix $[e,b]\in\mathbb P(E\oplus B)$. At most $h-1$ indices have
both $\ell_i(e)=0$ and $m_i(b)=0$, by independence on whichever
side has a nonzero vector. Fix a set of at most $s$ indices to
contain the support of the coefficients in \eqref{eq:g-psi}.
Outside this set there are at least $q-h+1-s$ nontrivial homogeneous
linear equations on the scalars. They are independent since each
uses its own pair of unknowns. This codimension is larger than
$p+h-1$. The finite union over possible sets of indices and projection
from the incidence over $[e,b]$ therefore exclude only a subset
with proper closure. Apply Lemma~\ref{lem:g-sparse}.
\end{proof}

\begin{lemma}\label{lem:g-smooth}
For general scalar coefficients in \eqref{eq:g-H}, $Y$ is smooth.
\end{lemma}

\begin{proof}
We exclude a common zero of the first derivatives on projective
space. For $b=0$ and $e\ne 0$, the $h$ derivatives in the $B$
directions impose independent affine equations on the scalars by
Lemma~\ref{lem:g-der}. The points $[a,e,0]$ vary in dimension
$h-1$. If $e=b=0$, the nonzero $z$ derivative suffices.

Suppose next that $e=0$ and $b\ne 0$. At such a point the derivative
of $H$ in the $z$ directions is zero, so a singular point must have
$a^{[2]}=0$, hence $a=0$. The $A$ derivatives in \eqref{eq:g-f}
impose conditions of codimension at least $d$ on $b$. Indeed for
$x\ne 0$ they are affine equations in $y$ with coefficient map the
transpose of multiplication by $x$, of rank $d$. The alternative
$x=0$ already costs $d$ coordinates. The projective dimension left
is at most $h-1-d$. The $p=h-d$ derivatives in $E$ impose that
many independent scalar equations.

Finally, for $e,b\ne 0$, the same transpose of multiplication by
$x$ occurs in the $A$ derivatives. The extra terms involving $a,z$
are independent of $y$. Once again the $x=0$ stratum already has
codimension $d$. After these conditions the projective dimension
is at most $2h-1-d$, while the $E,B$ derivatives impose $2h-d$
independent affine equations. These counts are unchanged by $H_0$
because it has no $A$ derivative and contributes only a translation
to the other equations. Each bad incidence has dimension strictly
less than the scalar space, as desired.
\end{proof}

\subsection{The local equations}

\begin{proof}[Proof of Theorem~\ref{thm:g-complete}]
Choose coefficients satisfying Lemmas~\ref{lem:g-exclusion} and
\ref{lem:g-smooth}. The ordinary rank estimate follows by adding the
bound for the fixed terms to $6q$. Equation~\eqref{eq:g-plane} and
the exclusion lemma prove the assertions on geometric points. It
remains to rule out infinitesimal directions leaving $\mathbb P(A)$.

At any point of $D_r(f)$ choose an $a$ chart and a unit minor of
size $r$ supported on the nonzero blocks of \eqref{eq:g-plane}.
Its rows and columns avoid both $E$ and $W_0$. In the local ring
of $D_r(f)$ write $J$ for the ideal of all the $e,b$ coordinates.
Arrange the matrix in pivot form
\[
 \begin{pmatrix}U&C\\ D&M\end{pmatrix},\qquad U\in\mathrm{GL}_r .
\]
In this ring $M-DU^{-1}C=0$, since each of its entries times
$\det U$ is a bordered minor. In the $E$ rows of $D$ and the
$W_0$ columns of $C$ all entries vanish modulo $J$, by the plane
calculation. Hence every entry of $\Psi(e,b)$ lies in $J^2$.
Injectivity in Lemma~\ref{lem:g-exclusion} gives a constant linear
left inverse to $\Psi$, so $J=J^2$. Nakayama's lemma gives $J=0$
because $J$ is contained in the maximal ideal. This computation
holds at every point of the rank scheme.

On the plane the first two pairs of blocks locally split off an
invertible part of size $4d$. Their remaining parts are zero by
constant rank on the reduced plane. Choose a unit entry in $L(a)$
and use the same pivot in each of the $k$ copies. After the resulting
$r$ pivots, the residual entries generate the ideal of the two-minors
of $L(a)$ locally. Indeed these entries are the bordered two-minors
divided by the chosen unit, and setting them to zero makes the
matrix factor through a free module of rank one. Repeating this
identical ideal $k$ times gives the same ideal. This proves the
assertion as schemes, including containment in $Y$.

For rationality we spell out the classical complementary-plane
construction, as in \cite{GHuy}. The two coordinate planes lie on
$Y$ since every term uses variables from both halves. Write
$\xi=(a,e)$. On the line joining $[\xi,0]$ and $[0,b]$ the equation
becomes
\[
 f(\lambda\xi,\mu b)=\lambda\mu
       \bigl(\lambda C_{21}(\xi,b)+\mu C_{12}(\xi,b)\bigr).
\]
Both coefficients are nonzero polynomials by the fixed terms
involving $z$ and $y$. For a general pair the third point has
$[\lambda,\mu]=[-C_{12},C_{21}]$. This construction is independent
of the representatives and the projections to the two planes
recover the pair. Its image has dimension $2h-2$, equal to $\dim Y$.
The smooth hypersurface is geometrically integral, since distinct
positive-degree factors would intersect over the algebraic closure
in this ambient dimension and give a singularity, as would a
repeated factor. The image is thus dense. This gives a birational
map from $\mathbb P^{h-1}\times\mathbb P^{h-1}$ over $\kk$.
\end{proof}

\begin{example}[An infinitesimal minimum]\label{ex:g-double}
Take $A=\kk^2$ and
\[
 L(a)=\begin{pmatrix}a_0&a_1\\a_1&0\end{pmatrix}.
\]
Here $X$ is supported at one point with local ring
$\kk[\epsilon]/(\epsilon^2)$. The minimum is $8+k$. On the
$a_0=1$ chart the last $k$ pivots each produce the same equation
$-a_1^2=0$. Exclusion of other geometric points alone would also
allow a reduced point or a much thicker scheme. It is the linear
left inverse in the preceding proof that eliminates the additional
coordinates without eliminating $\epsilon$.
\end{example}

\subsection{Differentials of the polar map}

The same scheme has an interpretation using only morphisms between
smooth varieties. For a bundle map, a rank bound below means the
closed scheme defined by the appropriate minors in local frames.

\begin{proposition}\label{prop:g-polar}
For the cubic of Theorem~\ref{thm:g-complete} the polar morphism
\[
 \pi_f\colon\mathbb P(V)\longrightarrow\mathbb P(V^*),\qquad
 [u]\longmapsto [df_u]
\]
is finite of degree $2^{2h-1}$. Its differential has minimum rank
$r-1$ and the differential of the Gauss map $\pi_f|_Y$ has minimum
rank $r-2$. Their minimum schemes are both $X$. The restriction
of $\pi_f$ to this scheme is a closed immersion.
\end{proposition}

\begin{proof}
Euler's identity $df_u(u)=3f(u)$ and smoothness exclude a base
point. The pullback of the hyperplane bundle is $\mathcal O(2)$.
A positive-dimensional projective fiber would contain a geometric
curve, contradicting positivity of this bundle on the curve.
Properness and quasi-finiteness give finiteness, and equality of
dimensions gives surjectivity. Pulling back $2h-1$ hyperplanes
gives the degree.

Locally choose representatives for $u$ and $df_u$ and extend each
to a frame. The identity $H_f(u)u=2df_u$ gives an invertible
radial pivot. The remaining map from $V/\langle u\rangle$ to
$V^*/\langle df_u\rangle$ represents the projective differential
up to trivializations. This proves the first rank shift by minors.
On $Y$, the tangent directions are $\ker df_u/\langle u\rangle$.
By symmetry their images annihilate $u$, a condition well defined
modulo $df_u$ on $Y$. Choose a transverse vector $w$ with
$df_u(w)=1$. Then $(H_f(u)w)(u)=2$ gives one more unit pivot
in the quotient by that target hyperplane. The remaining map into
the hyperplane represents the Gauss differential, with a zero
component transverse to it. This accounts for the second shift,
including the ideals. The previously proved scheme containment
$D_r(f)\subset Y$ ensures that intersection with $Y$ imposes no
further equation there. On $\mathbb P(A)$ the gradient has precisely
the quadratic Veronese coordinates in the $z$ slots and is zero
elsewhere, proving the closed immersion assertion.
\end{proof}

\section{Testing on cubics and on multiplication tensors}
\label{sec:g-test}

The Hessian construction gives two kinds of inputs to the rank
problem. One is the polarization itself. The other is the entire
multiplication table of a commutative algebra. The second choice
retains the prescribed scheme in the Jordan types of multiplication
by degree-one elements.

\subsection{From a smooth cubic to an algebra}

The connection between Lefschetz maps and Hessians was developed
by Maeno and Watanabe \cite{GMW} and extended to mixed Hessians
by Gondim and Zappal\`a \cite{GGZ}. Costa and Gondim \cite{GCG}
study Jordan types via mixed Hessians. We give the calculation
for cubics to specify the scheme structure and the cost of passing
to the full multiplication tensor.

Let $N=2h$ and take $f$ as in Theorem~\ref{thm:g-complete}.
Use the graded vector space
\[
 \mathcal A_f=\kk\oplus V\oplus V^*\oplus\kk\omega
\]
in degrees zero through three. Declare $1$ to be the unit and set
\[
 uv=T_f(u,v,-),\qquad u\phi=\phi u=\phi(u)\omega
 \quad (u,v\in V,\ \phi\in V^*).
\]
All products of degree above three are zero. Write $\mu_f$ for the
tensor of this multiplication. In the following statement $M_u$ is
the endomorphism of the entire algebra given by multiplication by $u$.
The scheme of a rank sequence for $M_u,M_u^2,M_u^3$ is defined by
the three sets of upper-rank minors on the open where the corresponding
lower bounds hold. This specifies a scheme even when the underlying
Jordan stratum is nonreduced.

\begin{proposition}\label{prop:g-algebra}
The algebra $\mathcal A_f$ is standard graded local Artinian
Gorenstein of Hilbert function $(1,N,N,1)$. It has the strong
Lefschetz property and has no nonzero geometric square-zero element
of degree one. The scheme on $\mathbb P(V)$ of Jordan type
\[
                (3^2,2^{r-2},1^{2N-2r})
\]
is $X$. After embedding $T_f$ by zero extension into the multiplication
format, one has
\[
               \rk(\mu_f-T_f)\le 6N+3 .
\]
\end{proposition}

\begin{proof}
Symmetry of $T_f$ gives commutativity and the only associativity
identity requiring verification, namely $(uv)w=u(vw)$. The positive
degree ideal is nilpotent with residue field $\kk$ and the
complementary multiplication pairings into the last degree are
perfect. Thus the socle is precisely $\kk\omega$. By smoothness
$T_f(u,u,-)\ne 0$ for every nonzero geometric vector. This proves
the square-zero assertion. Also, the products of two vectors span
$V^*$, for otherwise a nonzero annihilator in $V$ would give a zero
slice of $T_f$. The last degree is generated by pairing, proving
standard generation.

The finite polar morphism of Proposition~\ref{prop:g-polar} is
generically separable in characteristic zero. Its differential is
therefore generically invertible, hence so is $H_f$ by the radial
pivot calculation. A $\kk$-vector $u$ can be chosen with
$\det H_f(u)\,f(u)\ne 0$. Then
\[
 M_u:V\longrightarrow V^*,\qquad M_u^3:\kk\longrightarrow\kk\omega
\]
are isomorphisms. These are the complementary-degree strong
Lefschetz isomorphisms. Directly, the other positive powers
between individual degrees have maximal rank by $u^2\ne 0$ and
the perfect pairing.

For every nonzero $u$ the three ranks on the full algebra are
\[
 2+\operatorname{rank} H_f(u),\qquad
 2,\qquad
 \operatorname{rank}[f(u)].
\]
For the first, the degree-zero and degree-two source blocks each
provide a rank-one pivot. For the second, $u^2$ gives a nonzero
column and a nonzero row in disjoint blocks. These pivots can all
be taken over local rings at the respective points of projective
space. The last map is the scalar $f(u)$ from degree zero to
degree three. Consequently the bound sequence $(r+2,2,0)$ defines
$D_r(f)\cap Y=D_r(f)$ as schemes. The equalities of ranks hold
everywhere on this scheme at geometric points. Since $M_u^3=0$ on this locus, each block of
length three contributes exactly one to the rank of $M_u^2$ and
two to the rank of $M_u$. There are thus two such blocks and
$r-2$ blocks of length two. Subtracting the occupied dimensions
from $2N+2$ gives $2N-2r$ singleton blocks.

Finally, in degrees $(1,1)$ with output in degree two the structure
tensor is $T_f$ itself. The terms with one input in degree zero
cost at most $2(2N+2)-1$ simple tensors by writing the two unit
actions in a basis and counting their common entry once. The two
evaluation pairings cost $2N$ more, giving the claimed bound.
\end{proof}

\subsection{Uniform spectral stability}

We use the pointwise estimate underlying Proposition~\ref{prop:stableblocks} and Corollary~\ref{cor:arrayerror}. For all tensors in a common
format and all spectral points $F$,
\begin{equation}\label{eq:g-lipschitz}
 \big|F(U')-F(U)\big|\le \rk(U'-U).
\end{equation}
Ordinary addition of two arrays is a restriction of their direct
sum by the three fold maps. Applying this to $U'=U+(U'-U)$ gives
one direction since a spectral point is bounded by ordinary rank.
Interchanging the two arrays gives the other. A zero extension
does not affect $F$, since the injection and projection give
restrictions in both directions. We will therefore compare
different formats by first passing to a common extension.

For tuples $U=(U_1,\ldots,U_m)$ and $U'=(U'_1,\ldots,U'_m)$
depending on a parameter, suppose
\[
 \max_i\Rk(U_i)=O(L),\qquad
 \max_i\rk(U'_i-U_i)=o(L).
\]
Every row $(F(U_i)/L)_i$ then changes by $o(1)$ in the maximum
norm, uniformly in $F$. For each fixed homogeneous tensor polynomial
$P$ of degree $j$ with nonnegative integral coefficients, spectral
duality gives
\begin{equation}\label{eq:g-stable}
 \frac{\Rk(P(U'))-\Rk(P(U))}{L^j}=o(1).
\end{equation}
In fact both normalized ranks are maxima of $P$ on rows contained
in a fixed compact box. The difference of their maxima is bounded
by the supremum of the pointwise differences at the same $F$,
which tends to zero by uniform continuity. This argument allows a
finite list of polynomials of different degrees, each with its own
normalization.

\subsection{Geometric test families}

\begin{theorem}[Independent prescriptions]\label{thm:g-test}
Fix nonempty projective schemes $X_1,\ldots,X_m$ over $\kk$ and
choose for each input one of the two forms
\[
 T_{f_i}\qquad\text{or}\qquad\mu_{f_i},
\]
where $f_i$ defines a smooth rational cubic hypersurface in
$N$ variables with minimum Hessian rank scheme $X_i$. For the
second form impose also the properties of
Proposition~\ref{prop:g-algebra} with its prescribed Jordan scheme
$X_i$. The variable count $N$ is common and can be arbitrarily
large. The minimum Hessian rank $r$ can be taken common as well.

The scalar criterion of Theorem~\ref{thm:scalar} remains equivalent
to validity on these inputs alone. The limiting normalized
mixed-power profiles of Theorem~\ref{thm:profiles} are unchanged.
One can use either of the following conventions.
\begin{enumerate}
\item Fix any sufficiently large common $r$, independently of $N$.
\item Fix a sufficiently small positive constant $\lambda$ and put
$r=\lfloor\lambda N\rfloor$. At all geometric points outside
$X_i$, Hessian rank is at least $2r-O(1)$.
\end{enumerate}
For any strict failure there are witnessing sequences with individual
asymptotic ranks $N^{2/\sqrt 3+o(1)}$. The same exponent is possible
in the profile realization.
\end{theorem}

\begin{proof}
Choose presentations of dimensions $d_i$ with matrix sizes $t_i$
by Lemma~\ref{lem:g-present}. For $N=2h$ put $k_i=r-4d_i$.
For the first convention it suffices to take $r>4\max_i d_i$.
For the second choose
\[
          0<\lambda<\frac{1}{40(1+\max_i t_i)} .
\]
Then for all large $h$ the $k_i$ meet the hypotheses of
Theorem~\ref{thm:g-complete}, with second rank threshold
$4d_i+2k_i=2r-4d_i$. In particular the constants in the
linear cost estimates can be fixed before choosing any rows.

Fix a finite list of nonnegative rows $x_s\in\mathbb R^m$ with
every column positive somewhere and a number
$\sqrt 3/2<\beta<1$. Take separated arrays $B_s$ from
Theorem~\ref{thm:blocks} on a space $U$ of dimension
$\lceil n^\beta\rceil$, using coordinate bases to view them as
trilinear forms. On $U\oplus U$ define $D_s$ by
\begin{align*}
 D_s\big((a,b),(a',b'),(a'',b'')\big)
  ={}&B_s(a,a',b'')+B_s(a,b',a'')\\
     &+B_s(b,a',a'').
\end{align*}
By symmetry $D_s$ is the polarization of the mixed form
$3B_s(a,a,b)$. It is concise, since testing a slice on one vector
from each copy first detects $a$, and testing on two vectors from
the first copy then detects $b$. Each summand is a placement by
linear maps in the same factor order, and restriction to two first
copies and one second copy recovers $B_s$. Consequently
\[
 \Rk(B_s)\le\Rk(D_s)\le 3\Rk(B_s),\qquad
 \Rk(D_s\boxtimes D_t)\le 9\Rk(B_s\boxtimes B_t).
\]
The ratio of the mixed rank to the product of the separate ranks
still tends to zero for $s\ne t$.

Use the direct sums in the proof of Theorem~\ref{thm:rows} for
these lifted blocks, before any diagonal padding. In detail, let
$b_s=\Rk(D_s)$ and put
\[
 L=\left\lceil(\log n)\max_s b_s\right\rceil,\qquad
 U_i=\bigoplus_s\left\lfloor L x_{si}/b_s\right\rfloor D_s ,
\]
where a coefficient counts copies. The use of $b_s$ in place of
$\Rk(B_s)$ absorbs the cost of the lift. These sums have the row
limits of that theorem, since $L=n^{1+o(1)}$, $b_s/L=o(1)$
and the normalized pair products tend to zero. More explicitly,
for every $F$ the numbers $F(D_s)/b_s$ are in $[0,1]$ and all
but at most one are uniformly $o(1)$, by the pair estimates.
For each $s$ a maximizing $F$ makes its own number one and all
others $o(1)$. Thus for every fixed homogeneous positive polynomial
$P$ of degree $j$,
\[
                \Rk(P(U))/L^j\ \longrightarrow\ \max_s P(x_s).
\]

Each $U_i$ is already the polarization of a mixed cubic on two
alphabets of equal length. Indeed the direct sum is taken on
disjoint copies in each alphabet. The largest length $M$ is
$n^{\beta+o(1)}$ since the multiplicities are $n^{o(1)}$ when
nonzero and at least one copy occurs for all large $n$. Take
$h=3M+\max_i d_i$. Embed each first alphabet into $E$ and the
second into a complement of $W_0$ in $B$ for its own presentation.
This supplies $H_0$ for the completion theorem. The cost of passing
to $T_{f_i}$, and then if desired to $\mu_{f_i}$, is
$O(h)=o(L)$ in ordinary rank. Apply \eqref{eq:g-stable} to keep
every displayed limit. In particular each individual rank divided
by $L$ has a strictly positive limit, so the individual exponent
relative to $N$ tends to $1/\beta$. Using $2N+2$ for the algebra
side gives the same exponent.

If a scalar test fails strictly, an arbitrarily small positive
perturbation of the finite array ensures the column hypothesis
without losing the strict sign. All terms have a common degree,
so dividing by the same power of $L$ preserves the sign of the
limiting difference. This gives geometric witnesses for all
sufficiently large scales of the construction. Conversely, validity
for all tensors entails validity for this restricted family.

For a target profile take a finite set of exponents containing
the coordinate vectors. Choose one maximizing row from the compact
set of Theorem~\ref{thm:profiles} for each of those exponents.
The separate column maxima are one. The common normalization
therefore gives the same limits as division by products of the
individual ranks. Exhaust the exponents by increasing finite sets.
At step $j$ take $\beta_j\downarrow\sqrt 3/2$ and choose the scale
large enough for all profile errors at that step and all differences
of individual exponents from $1/\beta_j$ to be below $1/j$, with
$N$ strictly increasing. This proves the claimed realization. The
same diagonal choice for a fixed strict inequality preserves its
strict sign and gives the limiting exponent. No uniform estimate
in the number of rows or in $\beta$ is needed.
\end{proof}

\begin{example}[A reduced and a nonreduced locus]
Take $X_1$ to be a single rational point and $X_2$ the scheme of
Example~\ref{ex:g-double}. Use the rows $(1,0)$ and $(0,1)$.
The theorem's construction gives two smooth rational cubics of
the same dimension and the same minimum Hessian rank, yet
\[
 \frac{\Rk(T_{f_1}\boxtimes T_{f_2})}
 {\Rk(T_{f_1})\,\Rk(T_{f_2})}\longrightarrow 0 .
\]
The first minimum scheme is reduced and the second carries a
tangent direction. This distinction can be retained while replacing
either polarization by the multiplication tensor. In contrast,
two identical rows $(1,1)$ give limit one with exactly the same
prescriptions. Thus these local schemes allow both extreme limits.
\end{example}

\section{Joint spectral geometry with prescribed local schemes}

The preceding geometric test is insensitive to the local scheme even
when that scheme is nonreduced. One can ask a stronger question.
Do geometric restrictions affect the \emph{joint positions} of
spectral evaluations, including points which maximize no positive
polynomial? The distinction matters even for two coordinates. On
the union of the two unit coordinate segments and on the set of
their two outer endpoints, all increasing functions have the same
maximum. Only the first set contains points with coordinate sum
$1/2$. The following result places this intermediate behavior under
the same geometric control.

\begin{theorem}\label{thm:jointgeometry}
Let $\kk$ have characteristic zero. Fix any list of prescriptions
$X_1,\ldots,X_m$ and choices of polarization or multiplication as
in Theorem~\ref{thm:g-test}, with either convention for the common
minimum Hessian rank. Given any nonempty compact
$K\subset\mathbb R_{\ge0}^m$ star-shaped about zero and
$1<\kappa\le 2/\sqrt3$, there exist tuples $T^{(j)}$ satisfying
the prescriptions, with common cubic variable counts $N_j\to\infty$
and normalizing scales $L_j$, such that
\[
 d_{\rm H}(\mathcal I(T^{(j)},L_j),K)\to0,\qquad
 L_j=N_j^{\kappa+o(1)},\qquad
 \Rk(T_i^{(j)})=N_j^{\kappa+o(1)}\quad(1\le i\le m).
\]
\end{theorem}
\begin{proof}
We check a point in the proof where a direct appeal to stability
of homogeneous rank inequalities would be insufficient. We need
control of evaluations of the mixed lifts $D_s$ at intermediate
heights. For fixed finite rows $x_s$ with each column positive
somewhere, use the $D_s$ and $b_s$ of Theorem~\ref{thm:g-test}
and let $y_s(F)=F(D_s)/b_s$. At a fixed flattening point $F_0$,
\[
 y_s(F_0)\le 2\lceil n^\beta\rceil/b_s
             = n^{\beta-1+o(1)}\cdot O(1).
\]
In particular all coordinates tend to zero there. At a maximizer
for $D_s$ the $s$th coordinate is one. The products of distinct
coordinates are uniformly $o(1)$ by the mixed estimate for the
lifts. Write $\eta_n$ for their largest supremum, or zero with a
single row, and choose
$\tau_n=\max\{\sqrt{\eta_n},\max_s y_s(F_0),1/n\}$.
For $\tau_n\le t\le1$ connectedness supplies a point with
$y_s=t$. Every other coordinate is at most $\eta_n/t\le\tau_n$.
For $0\le t<\tau_n$ use $F_0$. Conversely at every point at most
one coordinate exceeds $\tau_n$. This proves convergence in
Hausdorff distance to the union of unit coordinate segments.

The linear map $y\mapsto\sum_s y_s x_s$ sends this union onto
the desired finite union of segments. The rounded direct copies
give this map with uniform error at most $\sum_s b_s/L=o(1)$
in the maximum norm. The geometric completions and the possible
changes to multiplication tensors add $O(N/L)=o(1)$ to that
error by Lemma~\ref{lem:pert}. Consequently the actual images
converge to the desired finite union, with logarithmic exponents
tending to $1/\beta$ as before.

Choose successively finer finite nets in $K$, add a strictly
positive row tending to zero, and use the diagonal selection of
Theorem~\ref{thm:compactstars}. The constants fixing the allowed
minimum ranks depend on the presentations alone. Thus these choices
remain valid when the number of net points increases. The extra
row guarantees the exponent conclusion even in a coordinate
identically zero on $K$.
\end{proof}

\begin{corollary}
In characteristic zero the comparisons of
Theorem~\ref{thm:nonmonotonestars} have the same scalar criterion
on the prescribed geometric inputs. For any fixed nonempty
projective scheme $X$ over that field, all four decision statements
of Theorem~\ref{thm:decision} hold if every variable is required to
be the polarization of a smooth rational cubic with minimum Hessian
rank scheme isomorphic to $X$. They also hold with the corresponding
multiplication tensors.
\end{corollary}
\begin{proof}
For the first assertion choose the compact union of segments from
zero to the rows of a strict violation. Nonnegativity and positive
homogeneity ensure that the maximum of each function on each
segment occurs at its outer endpoint. On a common compact box
Hausdorff convergence implies convergence of maxima by uniform
continuity. The common degree cancels the scale. The reverse
direction follows from validity on all tensors. For the decision
assertions one may also use Theorem~\ref{thm:g-test} directly.
The input to the decision procedure is the same list of polynomials
and weights, with $X$ fixed once and for all. The identity map on
lists preserves both yes and no instances. No geometric data need
be computed in the reduction.
\end{proof}

\subsection{An example with a continuum of exposed rows}
Take $m=2$ and $K=\{(x,y)\ge0:x^2+y^2\le1\}$. Prescribe a
rational point and a double point as in the preceding example.
Use any allowed exponent and let $S_j,T_j$ denote the two
polarizations. Along a single sequence, for all nonnegative
integers $a,b$,
\[
 \lim_j \frac{\Rk(a S_j\oplus b T_j)}{L_j}=\sqrt{a^2+b^2},
\]
where integer prefixes denote copy counts. In fact the absolute
error after division by $L_j$ is at most $(a+b)$ times the
Hausdorff error in the maximum norm. Thus the error divided by
$a+b$ tends to zero uniformly over nonzero integer pairs. For
positive integers $u,v$ the same sequence satisfies
\[
 \lim_j\frac{\Rk(S_j^{\boxtimes u}\boxtimes T_j^{\boxtimes v})}
                {L_j^{u+v}}
 =\left(\frac{u}{u+v}\right)^{u/2}
  \left(\frac{v}{u+v}\right)^{v/2}.
\]
The first formula follows by Cauchy--Schwarz with equality at the
normalized direction $(a,b)$. The second follows by maximizing on
the boundary after substituting $x^2+y^2=1$. The positive integer
directions are dense after normalization in the circular arc.
No fixed finite row set can give all the first maxima, since each
direction has its own unique maximizing point. This illustrates
the quantifier in the finite theorem. A prescribed inequality
needs only finitely many rows, while a single limiting family can
encode infinitely many distinct maximizers.

\subsection{Scope of the conclusions}
The decision theorem takes a finite expression as input and
quantifies over arbitrary dimensions. A decision about the rank of
a specified tensor, or a comparison restricted to a fixed format,
has different quantifiers. In particular the scalar algorithm gives
no upper bound here on the size of the first tensor counterexample.
The abstract diagnostic family identifies the separation needed
for all the comparisons. The quantitative tensor applications use
the stronger estimates in \cite{BRect}. The claims about entire
spectral images use the additional connectedness input
\cite{BZhou}. None of the complexity reductions assumes a procedure
for evaluating spectral points.

\paragraph{Authorship and verification.}
Artificial intelligence tools assisted in developing the arguments,
searching the literature, drafting the manuscript and checking proofs.
The review was mathematical and informal. No formal proof
verification is claimed.

\end{document}